\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\IfFileExists{mathpazo.sty}{\usepackage{mathpazo}}{}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx,booktabs,longtable,array,microtype,enumitem,tikz}
\usepackage{tocloft}
\renewcommand{\cftsecfont}{\normalfont}
\renewcommand{\cftsecpagefont}{\normalfont}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={The sharp arithmetic-geometric mean inequality for n positive operators},pdfauthor={Eren Ercan},pdfsubject={Matrix analysis and operator inequalities}}
\graphicspath{{./}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\diag}{diag}

\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\agm}{agm}
\DeclareMathOperator{\arccosh}{arccosh}
\DeclareMathOperator{\Ree}{Re}
\DeclareMathOperator{\Imm}{Im}
\DeclareMathOperator{\Hom}{Hom}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cP}{\mathcal P}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ip}[2]{\langle#1,#2\rangle}
\newcommand{\unorm}[1]{{\left\vert\kern-0.2ex\left\vert\kern-0.2ex\left\vert #1 \right\vert\kern-0.2ex\right\vert\kern-0.2ex\right\vert}}
\title{\vspace{-2.7em}The sharp arithmetic--geometric mean inequality\protect\\ for $n$ positive operators}
\author{Eren Ercan\\\small\href{mailto:eren321@gmail.com}{eren321@gmail.com}}
\date{\small 23 December 2026\vspace{-1.25em}}

\begin{document}
\maketitle
\begin{abstract}
Let $A_1,\dots,A_n$ be positive operators and $S=A_1+\cdots+A_n$. We prove
\[
 \prod_{j\le k}s_j(A_1A_2\cdots A_n)\le c_n^{\,k}\prod_{j\le k}\lambda_j(S)^n\qquad(k=1,2,\dots)
\]
with the best constant for every $n$ and every $k$. In particular $\norm{A_1\cdots A_n}\le c_n\norm{A_1+\cdots+A_n}^n$. For $n=2$ this is the arithmetic--geometric mean inequality of Bhatia and Kittaneh, with $c_2=\frac14$. The next constants are $c_3=\frac{\sqrt3}{18}$ and $c_4=\frac{27}{1024}$. Every $c_n$ is the minimum of an explicit rational function in $\lceil n/2\rceil$ variables, the extremal operators are unique up to unitary equivalence and direct summands, and
\[
 \lim_{n\to\infty}c_n\,\pi^n=\frac{\Gamma(1/4)^4}{2\pi^3}=\frac{4}{\agm(1,\sqrt2)^2},
\]
where $\agm$ is the arithmetic--geometric mean of Gauss. For $\norm S\le1$ the norm of the product can thus be of order $\pi^{-n}$, while it is at most $n^{-n}$ for commuting operators. For $d\times d$ matrices with $d<\lceil n/2\rceil$ the best constants are smaller, and we find them for every $d$.

The eigenvalues of all products $A_1\cdots A_n$ with $\norm S\le1$ fill the image of a regular polygon under $z\mapsto z^n$. This gives the best constant for the spectral radius,
\[
 \rho(A_1\cdots A_n)\le\Bigl(\frac{\norm{A_1+\cdots+A_n}}{n\sin(\pi/n)}\Bigr)^n\qquad(n\text{ even}),
\]
with $2n\sin(\pi/2n)$ in place of $n\sin(\pi/n)$ for odd $n$. We prove sharp forms in every Schatten norm and an extension to powers $A_i^{q_i}$ with $q_i\ge1$. For $n\ge3$ no inequality $s_j(A_1\cdots A_n)\le C\lambda_j(S)^n$ can hold for single singular values.
\end{abstract}

{\small\setlength{\parskip}{0pt}\renewcommand{\cftsecfont}{\normalfont\small}\renewcommand{\cftsecpagefont}{\normalfont\small}\tableofcontents}
\clearpage
\section*{Table of results}
\addcontentsline{toc}{section}{Table of results}
Throughout $A_1,\dots,A_n\ge0$, $S=A_1+\cdots+A_n$ and $n\ge2$.

\renewcommand{\arraystretch}{1.22}
{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.23\textwidth}>{\raggedright\arraybackslash}p{0.55\textwidth}>{\raggedright\arraybackslash}p{0.16\textwidth}@{}}
\toprule
Input & Conclusion & Statement and proof\\
\midrule
\endfirsthead
\toprule
Input & Conclusion & Statement and proof\\
\midrule
\endhead
Compact $A_i$, every $k\ge1$ & $\prod_{j\le k}s_j(A_1\cdots A_n)\le c_n^k\prod_{j\le k}\lambda_j(S)^n$, best constant for each $n$ and $k$. All unitarily invariant norms & \hyperref[thm:main]{Theorem~\ref*{thm:main}}\newline\hyperref[sec:scaling]{proof}\\
Bounded $A_i$ & $\norm{A_1\cdots A_n}\le c_n\norm S^n$. The best constant $c_n$ is the minimum of an explicit rational function in $\lceil n/2\rceil$ variables. $c_2=\frac14$, $c_3=\frac{\sqrt3}{18}$, $c_4=\frac{27}{1024}$, closed forms for $c_5$ and $c_6$ & \hyperref[thm:constants]{Theorem~\ref*{thm:constants}}\newline\hyperref[sec:spectrumW]{proof}\\
$n\to\infty$ & $c_n\pi^n\to\Gamma(1/4)^4/(2\pi^3)=4/\agm(1,\sqrt2)^2=2.7864\ldots$ & \hyperref[thm:constants]{Theorem~\ref*{thm:constants}}\newline\hyperref[sec:limit]{proof}\\
Bounded $A_i$, $\norm S\le1$ & The spectra of all products $A_1\cdots A_n$ fill $\{z^n:z\in\cZ_n\}$, $\cZ_n$ a regular polygon. $\rho(A_1\cdots A_n)\le(\norm S/(n\sin\frac\pi n))^n$ for even $n$ & \hyperref[thm:spectrum]{Theorem~\ref*{thm:spectrum}}\newline\hyperref[sec:cyclic]{proof}\\
Compact $A_i$, $1\le p\le\infty$ & $\bigl(\sum_j|\lambda_j(A_1\cdots A_n)|^{p/n}\bigr)^{1/p}\le C_{n,p}\norm S_p$, best constant, and the same for singular values. $|\Tr A_1\cdots A_n|\le C_{n,n}^n\Tr S^n$ & \hyperref[thm:schatten]{Theorem~\ref*{thm:schatten}}\newline\hyperref[sec:schatten]{proof}\\
$n\ge3$ & $s_2(A_1\cdots A_n)/\lambda_2(S)^n$ is unbounded & \hyperref[prop:pointwise]{Proposition~\ref*{prop:pointwise}}\\
$\dim H<\infty$ & Equality $\norm{A_1\cdots A_n}=c_n\norm S^n$ holds if and only if the $A_i$ contain one family of rank-one operators on $\C^{\lceil n/2\rceil}$ as a direct summand & \hyperref[prop:equality]{Proposition~\ref*{prop:equality}}\\
Positive $d\times d$ matrices & Best constants $c_{n,d}$ for the norm and $\bigl(\sin\frac{\pi d}n/(n\sin\frac\pi n)\bigr)^n$ for the spectral radius. Bounds for $\prod_{j\le k}s_j$ between $c_n$ and the determinant inequality & \hyperref[thm:size]{Theorem~\ref*{thm:size}}\newline\hyperref[sec:size]{proof}\\
\midrule
Any product $A_1\cdots A_n$ & Its eigenvalues and singular values come from $n$-tuples of vectors $v^1,\dots,v^k$ with $\sum_{l,i}v_i^l(v_i^l)^*\le S$ & \hyperref[lem:strands]{Lemma~\ref*{lem:strands}}\newline\hyperref[prop:strands]{Proposition~\ref*{prop:strands}}\\
Spectrum of the optimal tridiagonal matrix & Points where a polynomial of degree $n$ takes the values $1,-1,1,\dots$. Its leading coefficient is $2^{n-1}c_n$ & \hyperref[lem:tau]{Lemma~\ref*{lem:tau}}\\
Function $D$ of $n$ frames of rank $k$, homogeneous of degree one in each $\det$ & $D\le M$ for sum $\le1$ implies $D\le M\prod_{j\le k}\lambda_j(B)^n$ for sum $\le B$ & \hyperref[thm:scaling]{Theorem~\ref*{thm:scaling}}\\
Optimal matrix for $n=\infty$ & Jacobi matrix on the half line with corner $\ln2$ and a spectral density given by Gamma functions & \hyperref[prop:optimal]{Proposition~\ref*{prop:optimal}}\\
\midrule
Exponents $q_i\ge1$ & Sharp inequality for $A_1^{q_1}\cdots A_n^{q_n}$. Closed constant for $\norm{A^\alpha B^\beta}$ & \hyperref[thm:powers]{Theorem~\ref*{thm:powers}}\newline\hyperref[cor:two]{Corollary~\ref*{cor:two}}\\
Kernel $0\le K\le1$ & $|K(x_1,x_2)\cdots K(x_n,x_1)|\le(n\sin\frac\pi n)^{-n}$ for even $n$. Bound for truncated correlations of determinantal processes & \hyperref[cor:kernel]{Corollary~\ref*{cor:kernel}}\\
\bottomrule
\end{longtable}}

\section{Introduction}\label{sec:intro}
\subsection{The inequality}
Nonnegative numbers satisfy $a_1a_2\cdots a_n\le n^{-n}(a_1+\cdots+a_n)^n$. For two positive operators Bhatia and Kittaneh proved $\norm{AB}\le\frac14\norm{A+B}^2$ \cite{BK90,BK00,BK08}, and Drury proved $s_j(AB)\le\frac14\lambda_j(A+B)^2$ for every $j$ \cite{Drury}. For more factors Recht and R\'e asked whether the average of $A_{\sigma(1)}\cdots A_{\sigma(n)}$ over all orders obeys the scalar inequality \cite{RR}. Lai and Lim confirmed this for at most three factors and proved that it fails for five \cite{LaiLim}, see also \cite{IKW}. We find the best constant for a product in a given order, for every $n$.

Let $A_1,\dots,A_n$, $n\ge2$, be positive (semidefinite) operators on a complex Hilbert space $H$ and put
\[
 S=A_1+A_2+\cdots+A_n,\qquad T=A_1A_2\cdots A_n .
\]
Singular values $s_1(T)\ge s_2(T)\ge\cdots$ and eigenvalues $|\lambda_1(T)|\ge|\lambda_2(T)|\ge\cdots$ are counted with multiplicity, $\rho(T)$ is the spectral radius and $\norm{\cdot}_p$ is the Schatten norm, with $\norm\cdot_\infty=\norm\cdot$. Inner products are linear in the second variable. Define
\begin{equation}\label{eq:cn}
 c_n=\max\Bigl\{(G_{11}G_{nn})^{1/2}\,G_{12}G_{23}\cdots G_{n-1,n}\;:\;G=G^{\mathsf T}\in\R^{n\times n},\ 0\le G\le1,\ G_{i,i+1}\ge0\Bigr\}.
\end{equation}
The function is log-concave and the set is compact and convex.

\begin{theorem}[Main inequality]\label{thm:main}
Let $A_1,\dots,A_n$ be positive compact operators with sum $S$. For every $k\ge1$
\begin{equation}\label{eq:main}
 \prod_{j=1}^ks_j(A_1A_2\cdots A_n)\le c_n^{\,k}\prod_{j=1}^k\lambda_j(S)^n .
\end{equation}
The constant $c_n^k$ is best possible for every $n$ and $k$. Consequently
\[
 \unorm{\,|A_1\cdots A_n|^u\,}\le c_n^{\,u}\,\unorm{S^{nu}}
\]
for every $u>0$ and every unitarily invariant norm, and $\norm{A_1\cdots A_n}\le c_n\norm S^n$ for all bounded positive operators.
\end{theorem}

\begin{theorem}[The constants]\label{thm:constants}
Let $N=\lceil n/2\rceil$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt,topsep=2pt]
\item For every $n$
\begin{equation}\label{eq:min}
 c_n=\frac1{2^{n-1}n^n}\,\min_{\lambda_1>\cdots>\lambda_N>0}(\lambda_1+\cdots+\lambda_N)^n\,\Phi_n(\lambda),
\end{equation}
where, with $\lambda_{N+1}=0$ in the second case,
\[
 \Phi_n(\lambda)=\sum_{j=1}^{N}\frac1{\lambda_j}\prod_{l\ne j}\frac1{|\lambda_j^2-\lambda_l^2|}\quad(n\text{ odd}),\qquad
 \Phi_n(\lambda)=\sum_{j=1}^{N+1}\,\prod_{l\ne j}\frac1{|\lambda_j^2-\lambda_l^2|}\quad(n\text{ even}).
\]
The minimizer is unique up to scaling. The maximizer $G$ in \eqref{eq:cn} is unique, and it is a projection of rank $N$.
\item $c_2=\frac14$, $c_3=\frac{\sqrt3}{18}$, $c_4=\frac{27}{1024}$, $c_5=\frac{117+62\sqrt6}{28125}$, $c_6=\frac{11133+1837\sqrt{33}}{7962624}$.
\item For every $n$ one has $R_n^n\le c_n\le U_n^n$, where
\begin{equation}\label{eq:RU}
 R_n=\begin{cases}\dfrac1{n\sin(\pi/n)}&n\text{ even}\\[2.2ex]\dfrac1{2n\sin(\pi/2n)}&n\text{ odd}\end{cases}\qquad
 U_n=\begin{cases}\dfrac{1+\cot(\pi/2n)}{2n}&n\text{ even}\\[2.2ex]\dfrac{1+\csc(\pi/2n)}{2n}&n\text{ odd.}\end{cases}
\end{equation}
\item $\displaystyle\lim_{n\to\infty}c_n\pi^n=\frac{\Gamma(1/4)^4}{2\pi^3}=\frac4{\agm(1,\sqrt2)^2}=2.786407\ldots$
\end{enumerate}
\end{theorem}

\begin{figure}[!t]
\centering
\input{fig_regions.tex}
\caption{\textbf{Where the eigenvalues of $A_1A_2\cdots A_n$ lie when $A_1+\cdots+A_n\le1$.} Top row: the polygons $n\cZ_n$ of \eqref{eq:Zn} and their circumradius $nR_n$. Bottom row: the image under $z\mapsto z^n$ is the set of all eigenvalues, scaled by $n^n$. Commuting operators reach only the orange segment $[0,1]$. For $n=2,3$ the spectral radius obeys the scalar inequality. From $n=4$ on it exceeds it, by the factors $4$, $11.09$, $64$ for $n=4,5,6$. Each dot is an eigenvalue of a product of $n$ random positive matrices.}
\label{fig:regions}
\end{figure}

The constant is attained by the rank-one operators $A_i=g_ig_i^{\mathsf T}$, where $g_1,\dots,g_n$ are the columns of the projection $G$. They act on its range, which has dimension $\lceil n/2\rceil$, and their sum is the identity there. Up to unitary equivalence and direct summands these are the only extremal operators (Proposition~\ref{prop:equality}). For $n=3,4,5$ the minimum in \eqref{eq:min} reduces to one variable:
\begin{equation}\label{eq:onevar}
 27\,c_3=\min_{0<r<1}\frac{(1+r)^3}{4r(1-r)},\qquad
 256\,c_4=\min_{0<r<1}\frac{(1+r)^3}{4r^2(1-r)},\qquad
 3125\,c_5=\min_{0<r<1}\frac{(1+r)^5}{4r^3(1-r)} .
\end{equation}
The inequality can also be read as $\norm{A_1+\cdots+A_n}\ge c_n^{-1/n}\norm{A_1\cdots A_n}^{1/n}$, and $c_n^{-1/n}\to\pi$ by (iv). For commuting operators the factor is $n$.

For the spectrum the constant is elementary and the full set of eigenvalues is known. Let $\omega=e^{2\pi i/n}$ and
\begin{equation}\label{eq:Zn}
 \cZ_n=\Bigl\{\frac1n\sum_{l=0}^{n-1}\gamma_l\,\omega^l:\ 0\le\gamma_l\le1\Bigr\}.
\end{equation}
This is a regular polygon centred at $0$ with circumradius $R_n$. It has $n$ sides for even $n$ and $2n$ sides for odd $n$, and $\cZ_2=[-\frac12,\frac12]$.

\begin{theorem}[The spectrum]\label{thm:spectrum}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item The union of the spectra of all products $A_1\cdots A_n$ of positive operators with $\norm{A_1+\cdots+A_n}\le1$ is $\{z^n:z\in\cZ_n\}$.
\item $\rho(A_1\cdots A_n)\le R_n^n\norm{A_1+\cdots+A_n}^n$, and $R_n^n$ is best possible.
\item For compact $A_i$ and every $k\ge1$ one has $\prod_{j\le k}|\lambda_j(A_1\cdots A_n)|\le R_n^{nk}\prod_{j\le k}\lambda_j(S)^n$.
\end{enumerate}
\end{theorem}

Since $R_2=\frac12$ and $R_3=\frac13$, the spectral radius of a product of two or three positive operators satisfies the scalar inequality, and $R_4=\frac{\sqrt2}4>\frac14$ shows that four operators do not. Figure~\ref{fig:regions} shows the sets. For Schatten norms put $1/p+1/p'=1$ and
\begin{equation}\label{eq:Cnp}
\begin{aligned}
 C_{n,p}&=\frac1n\,\max_\theta\,\Bigl(\sum_{l=0}^{n-1}\bigl(\cos(\theta-\tfrac{2\pi l}n)\bigr)_+^{p'}\Bigr)^{1/p'},\\
 c_{n,p}&=\sup_{v}\,\bigl(|v_1|\,|\ip{v_1}{v_2}\cdots\ip{v_{n-1}}{v_n}|\,|v_n|\bigr)^{1/n}\,\Bigl\|\sum_iv_iv_i^*\Bigr\|_p^{-1},
\end{aligned}
\end{equation}
the supremum being over $n$-tuples of vectors, not all zero. Thus $C_{n,\infty}=R_n$, $c_{n,\infty}^n=c_n$ and $C_{n,1}=c_{n,1}=\frac1n$.

\begin{theorem}[Schatten norms]\label{thm:schatten}
Let $1\le p\le\infty$ and let $A_i\ge0$ be compact with $\norm S_p<\infty$. Then
\begin{equation}\label{eq:schatten}
 \Bigl(\sum_j|\lambda_j(A_1\cdots A_n)|^{p/n}\Bigr)^{1/p}\le C_{n,p}\norm{S}_p,\qquad
 \Bigl(\sum_js_j(A_1\cdots A_n)^{p/n}\Bigr)^{1/p}\le c_{n,p}\norm{S}_p ,
\end{equation}
and both constants are best possible. In particular $|\Tr A_1\cdots A_n|\le C_{n,n}^n\Tr S^n$.
\end{theorem}

For $n=3$ and $n=4$ the trace inequality reads
\[
 |\Tr A_1A_2A_3|\le\tfrac1{27}\Tr(A_1+A_2+A_3)^3,\qquad
 |\Tr A_1A_2A_3A_4|\le\tfrac1{128}\Tr(A_1+A_2+A_3+A_4)^4,
\]
and both are sharp. For $n=2$ Drury's theorem is stronger than \eqref{eq:main}, because it bounds each singular value separately. From $n=3$ on the products over $j\le k$ are the correct form.

\begin{proposition}[No bound for single singular values]\label{prop:pointwise}
For $n\ge3$ there is no constant $C$ with $s_2(A_1\cdots A_n)\le C\lambda_2(S)^n$ for all positive $2\times2$ matrices, and none with $|\lambda_2(A_1\cdots A_n)|\le C\lambda_2(S)^n$.
\end{proposition}
\begin{proof}
For $t\ge2$ let
\[
 A_1=\begin{pmatrix}t^2&t\\t&2\end{pmatrix},\quad A_2=\begin{pmatrix}t^{-2}&0\\0&1\end{pmatrix},\quad A_3=\begin{pmatrix}t^2&-t\\-t&2\end{pmatrix},\quad
 A_1A_2A_3=\begin{pmatrix}0&t\\-t&3\end{pmatrix}.
\]
Here $A_1+A_2+A_3=\diag(2t^2+t^{-2},5)$, so $\lambda_2(S)=5$. The product has determinant $t^2$ and singular values with difference $3$, hence $s_2=\frac12(\sqrt{4t^2+9}-3)$, and both eigenvalues have modulus $t$. For $n>3$ add the factors $A_4=\cdots=A_n=1$, which gives $\lambda_2(S)=n+2$.
\end{proof}

\subsection{Matrices of a given size}
The extremal operators in Theorem~\ref{thm:constants} act on a space of dimension $\lceil n/2\rceil$. For smaller matrices the constants are smaller. For real $x>0$ let $c_{n,x}$ be the maximum in \eqref{eq:cn} under the additional condition $\Tr G\le x$.

\begin{theorem}[Matrices of a given size]\label{thm:size}
Let $A_1,\dots,A_n$ be positive $d\times d$ matrices with sum $S$.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=2pt,topsep=2pt]
\item $\norm{A_1\cdots A_n}\le c_{n,d}\norm S^n$, and the constant is best possible. One has $c_{n,1}=n^{-n}$ and
\[
 c_{n,1}<c_{n,2}<\cdots<c_{n,\lceil n/2\rceil}=c_n .
\]
For $d\le\lceil n/2\rceil$ the maximizer $G$ for $c_{n,d}$ is unique, and it is a projection of rank $d$.
\item If $d\le\frac n2$, then $\displaystyle\rho(A_1\cdots A_n)\le\Bigl(\frac{\sin(\pi d/n)}{n\sin(\pi/n)}\Bigr)^n\norm S^n$, and the constant is best possible.
\item For $1\le k\le d$
\[
 \prod_{j=1}^ks_j(A_1\cdots A_n)\le c_{n,d/k}^{\,k}\,\prod_{j=1}^k\lambda_j(S)^n,\qquad
 \prod_{j=1}^k|\lambda_j(A_1\cdots A_n)|\le\Bigl(\frac{\sin(\pi d/kn)}{n\sin(\pi/n)}\Bigr)^{nk}\prod_{j=1}^k\lambda_j(S)^n,
\]
where $d\le\frac{kn}2$ in the second inequality. The constants are best possible if $k$ divides $d$.
\item If $n\to\infty$ and $d/n\to\delta\in(0,\frac12]$, then $c_{n,d}^{1/n}\to\frac1\pi\sin\pi\delta$. If $d$ is fixed, then $c_{n,d}\,(n/d)^n\to1$.
\end{enumerate}
\end{theorem}

For $k=d$ the first inequality in (iii) is the determinant inequality $\prod_i\det A_i\le(n^{-d}\det S)^n$, and for $k\le d/\lceil n/2\rceil$ its constant is that of Theorem~\ref{thm:main}. The estimate
\[
 \norm{A_1\cdots A_n}\le\norm{A_1}\cdots\norm{A_n}\le\bigl(\tfrac1n\Tr S\bigr)^n\le\bigl(\tfrac dn\bigr)^n\norm S^n
\]
is elementary. By (iv) it cannot be improved asymptotically for a fixed size $d$. So for $2\times2$ matrices the scalar inequality already fails by a factor that grows like $2^n$.

\subsection{Three operators}\label{sec:three}
For $n=3$ the maximum in \eqref{eq:cn} is attained at $G=1-\nu\nu^{\mathsf T}$ with $\nu=(\sqrt u,-\sqrt{1-2u},\sqrt u)$. The value is
\[
 G_{11}G_{12}G_{23}=(1-u)\,u\,(1-2u),
\]
which is largest at $u=\frac{3-\sqrt3}6$, where it equals $\frac{\sqrt3}{18}$. The corresponding operators are $A_i=v_iv_i^*$ with
\[
 v_1=\Bigl(\sqrt{\tfrac12-u},\,\sqrt{\tfrac12}\Bigr),\qquad v_2=\bigl(\sqrt{2u},\,0\bigr),\qquad v_3=\Bigl(\sqrt{\tfrac12-u},\,-\sqrt{\tfrac12}\Bigr)
\]
in $\R^2$, and $A_1+A_2+A_3=1$. Their product has norm $\frac{\sqrt3}{18}=0.0962\ldots$, and commuting operators give at most $\frac1{27}=0.0370\ldots$. The first constants are listed here.
\begin{center}
\renewcommand{\arraystretch}{1.18}\small
\begin{tabular}{@{}cclrr@{}}
\toprule
$n$&$c_n$&decimal value&\quad$n^nc_n$&\quad$(nR_n)^n$\\
\midrule
$2$&$1/4$&$0.25$&$1$&$1$\\
$3$&$\sqrt3/18$&$0.0962250449$&$2.598$&$1$\\
$4$&$27/1024$&$0.0263671875$&$6.75$&$4$\\
$5$&$(117+62\sqrt6)/28125$&$0.0095597641$&$29.87$&$11.09$\\
$6$&$(11133+1837\sqrt{33})/7962624$&$0.0027234441$&$127.1$&$64$\\
$7$&minimum \eqref{eq:min}&$0.0009583494$&$789.2$&$289.2$\\
$8$&minimum \eqref{eq:min}&$0.0002791499$&$4683$&$2174$\\
\bottomrule
\end{tabular}
\end{center}
The last two columns compare the best constants for the norm and for the spectral radius with the constant $n^{-n}$ of commuting operators.

\subsection{The four steps of the proof}
\emph{Vectors.} A product $A_1\cdots A_n$ is triangular with respect to the flags of subspaces that it generates. Its diagonal entries are products of inner products, with one $n$-tuple of vectors for each eigenvalue or singular value (Section~\ref{sec:strands}). Gram matrices then turn single eigenvalues and the norm into finite extremal problems (Sections~\ref{sec:cyclic} and~\ref{sec:chains}).

\emph{The optimal matrix.} The dual of the problem \eqref{eq:cn} is a problem for tridiagonal matrices $W$. The eigenvalues of the optimal $W$ are $n$ points at which a polynomial of degree $n$ takes the values $1,-1,1,\dots$. This gives the formula \eqref{eq:min} and shows that $G$ is a projection (Section~\ref{sec:spectrumW}).

\emph{Growth with the sum.} For $k\ge2$ the eigenvalues of $S$ enter through $\lambda_1(S)\cdots\lambda_k(S)$. We follow the maximum of the left side of \eqref{eq:main} while $S$ grows. At a maximizer the $n$ factors become $n$ orthogonal projections of rank $k$ in the metric given by the Lagrange multiplier. Their sum is at most $n$, and this is the bound needed for the rate of growth (Section~\ref{sec:scaling}).

\emph{The half line.} As $n\to\infty$ the optimal $W$ approaches, near each of its two corners, one Jacobi matrix on the half line. This matrix is found in closed form through Gamma functions (Section~\ref{sec:limit}).

\section{Reduction to rank-one operators}\label{sec:strands}
For $v=(v_1,\dots,v_n)\in H^n$ put
\[
 S(v)=\sum_{i=1}^nv_iv_i^*,\qquad Z(v)=\ip{v_1}{v_2}\ip{v_2}{v_3}\cdots\ip{v_n}{v_1},\qquad
 L(v)=|v_1|\,|\ip{v_1}{v_2}\cdots\ip{v_{n-1}}{v_n}|\,|v_n| .
\]
If $A_i=v_iv_i^*$, then $A_1\cdots A_n=v_1\ip{v_1}{v_2}\cdots\ip{v_{n-1}}{v_n}v_n^*$ has norm $L(v)$ and its only possible nonzero eigenvalue is $Z(v)$. The next lemma reduces all products to this case.

\begin{lemma}\label{lem:strands}
Let $T=A_1\cdots A_n$ be injective on a subspace $F$ with $\dim F=k<\infty$, and let $F^1\subset F^2\subset\cdots\subset F^k=F$ with $\dim F^l=l$. There are operators $V_i=(v_i^1,\dots,v_i^k):\C^k\to H$, $1\le i\le n$, such that
\begin{enumerate}[label=\textup{(\alph*)},itemsep=1pt,topsep=2pt]
\item $V_iV_i^*=\sum_lv_i^l(v_i^l)^*\le A_i$;
\item $Tx=V_1(V_1^*V_2)(V_2^*V_3)\cdots(V_{n-1}^*V_n)V_n^*x$ for $x\in F$, and $\spn(v_1^1,\dots,v_1^l)=TF^l$;
\item $V_i^*V_{i+1}$ is upper triangular for $1\le i<n$, and $\ip{v_n^l}x=0$ for $x\in F^m$ with $m<l$.
\end{enumerate}
\end{lemma}
\begin{proof}
Put $F_{n+1}^l=F^l$ and $F_i^l=A_iF_{i+1}^l$ for $i=n,\dots,1$. Every $F_i^l$ has dimension $l$. Choose orthonormal vectors $o_i^1,\dots,o_i^k$ with $\spn(o_i^1,\dots,o_i^l)=A_i^{1/2}F_{i+1}^l$ and set $v_i^l=A_i^{1/2}o_i^l$. Then
\[
 V_iV_i^*=A_i^{1/2}\Bigl(\sum_lo_i^l(o_i^l)^*\Bigr)A_i^{1/2}\le A_i,\qquad
 V_iV_i^*x=A_ix\ \ (x\in F_{i+1}^k),\qquad \spn(v_i^1,\dots,v_i^l)=F_i^l .
\]
This gives (a) and (b). For $x\in F_{i+1}^m$ and $m<l$ we have $\ip{v_i^l}x=\ip{o_i^l}{A_i^{1/2}x}=0$. With $x=v_{i+1}^m$, and with $x\in F^m$ for $i=n$, this is (c).
\end{proof}

\begin{figure}[!t]
\centering
\begin{tikzpicture}[x=0.52cm,y=0.52cm]
\definecolor{sa}{HTML}{257DE0}\definecolor{sb}{HTML}{F47230}\definecolor{sc}{HTML}{00A888}
\newcommand{\blk}[2]{\begin{scope}[shift={(#1,0)}]
 \fill[black!7] (1,2) rectangle (3,3) (2,1) rectangle (3,2);
 \draw[black!25,line width=.3pt] (0,0) grid (3,3);
 \draw[black!60,line width=.6pt] (0,0) rectangle (3,3);
 \node[font=\small] at (1.5,3.75) {$#2$};\end{scope}}
\blk{0}{V_1^*V_2}\blk{4.6}{V_2^*V_3}\blk{9.2}{V_3^*V_4}\blk{16.2}{V_n^*V_1}
\node at (14.1,1.5) {$\cdots$};
\foreach \c/\y/\k in {sa/2.5/0,sb/1.5/1,sc/.5/2}{
 \draw[\c,line width=1.1pt,opacity=.8] (-.7,\y)--(13.2,\y) (15.0,\y)--(20.4,\y);
 \foreach \s in {0,4.6,9.2,16.2} \fill[\c,rounded corners=1.2pt] (\s+\k+.12,\y-.38) rectangle (\s+\k+.88,\y+.38);}
\node at (21.1,1.5) {$=$};
\begin{scope}[shift={(21.9,0)}]
 \fill[black!7] (1.6,2) rectangle (4.8,3) (3.2,1) rectangle (4.8,2);
 \draw[black!60,line width=.6pt] (0,0) rectangle (4.8,3);
 \node[sa] at (.8,2.5) {$\lambda_1$};\node[sb] at (2.4,1.5) {$\lambda_2$};\node[sc] at (4.0,.5) {$\lambda_3$};
 \node[font=\small] at (2.4,3.75) {$T|_F$};
\end{scope}
\node[font=\small] at (12.8,-1.35) {$\textcolor{sa}{S(v^1)}+\textcolor{sb}{S(v^2)}+\textcolor{sc}{S(v^3)}\;\le\;A_1+A_2+\cdots+A_n$,\qquad
 $\lambda_l=\ip{v_1^l}{v_2^l}\ip{v_2^l}{v_3^l}\cdots\ip{v_n^l}{v_1^l}$};
\end{tikzpicture}
\caption{\textbf{How a product of positive operators splits} ($k=3$). In adapted bases every block $V_i^*V_{i+1}$ is upper triangular (the white cells below the diagonal are $0$). The coloured diagonal entries along one row are the inner products $\ip{v_i^l}{v_{i+1}^l}$ of one $n$-tuple $v^l$, and their product is the eigenvalue $\lambda_l$. The tuples share the sum $S$ and do not interact otherwise.}
\label{fig:strands}
\end{figure}

\begin{proposition}\label{prop:strands}
Let $T=A_1\cdots A_n$ be compact.
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item Let $\lambda_1,\dots,\lambda_k$ be nonzero eigenvalues of $T$, repeated at most according to algebraic multiplicity. There are $v^1,\dots,v^k\in H^n$ with $\sum_lS(v^l)\le S$ and $\lambda_l=Z(v^l)$.
\item If $s_k(T)>0$, there are $v^1,\dots,v^k\in H^n$ with $\sum_lS(v^l)\le S$ and $s_l(T)\le L(v^l)$.
\end{enumerate}
The operators $V_i=(v_i^1,\dots,v_i^k)$ satisfy $V_iV_i^*\le A_i$, and in the two cases, with $V_{n+1}=V_1$,
\begin{equation}\label{eq:dets}
 \prod_{l\le k}|\lambda_l|=\prod_{i=1}^n|\det V_i^*V_{i+1}|,\qquad
 \prod_{l\le k}s_l(T)\le\det(V_1^*V_1)^{1/2}\prod_{i=1}^{n-1}|\det V_i^*V_{i+1}|\,\det(V_n^*V_n)^{1/2}.
\end{equation}
\end{proposition}
\begin{proof}
(i) Choose $T$-invariant subspaces $F^1\subset\cdots\subset F^k$ such that $T$ acts on $F^l/F^{l-1}$ as $\lambda_l$. In Lemma~\ref{lem:strands} we have $TF^l=F^l$, so $v_1^m\in F^m$ and $V_n^*V_1$ is upper triangular as well. The matrix of $T$ on $F$ in the basis $v_1^1,\dots,v_1^k$ is
\[
 (V_1^*V_2)(V_2^*V_3)\cdots(V_n^*V_1),
\]
and its $l$-th diagonal entry is $\prod_i\ip{v_i^l}{v_{i+1}^l}=Z(v^l)$.

(ii) Let $Tx_l=s_ly_l$ be the singular value decomposition, $F^l=\spn(x_1,\dots,x_l)$, $X=(x_1,\dots,x_k)$ and $Y=(y_1,\dots,y_k)$. Then
\[
 \diag(s_1,\dots,s_k)=Y^*TX=(Y^*V_1)(V_1^*V_2)\cdots(V_{n-1}^*V_n)(V_n^*X)
\]
is a product of upper triangular matrices, since $v_1^m\in TF^m=\spn(y_1,\dots,y_m)$. Its diagonal gives $s_l=\ip{y_l}{v_1^l}\ip{v_1^l}{v_2^l}\cdots\ip{v_n^l}{x_l}\le L(v^l)$. Taking determinants and using $|\det Y^*V_1|^2=\det(V_1^*YY^*V_1)\le\det V_1^*V_1$ gives \eqref{eq:dets}.
\end{proof}

Simultaneous triangular forms of this kind are known as the periodic Schur decomposition \cite{BGV}. Here positivity adds the bound $\sum_lS(v^l)\le S$. Figure~\ref{fig:strands} shows the case of eigenvalues.

\section{Cyclic products and the spectrum}\label{sec:cyclic}
Let $K_{ij}=\ip{v_i}{v_j}$ be the Gram matrix of $v\in H^n$. It has the same nonzero eigenvalues as $S(v)$, and $Z(v)=K_{12}K_{23}\cdots K_{n1}$. Averaging over cyclic shifts makes $K$ circulant. For unit vectors this symmetrization was used in \cite{Bargmann} to find the values of $Z(v)$. We need it for a given spectrum.

\begin{lemma}\label{lem:cyclic}
Let $K\ge0$ be an $n\times n$ matrix and $K_{12}K_{23}\cdots K_{n1}=h^ne^{in\psi}$ with $h>0$. There are $\gamma_0,\dots,\gamma_{n-1}\ge0$, majorized by the eigenvalues of $K$, such that
\[
 \frac1n\sum_{l=0}^{n-1}\gamma_l\,\omega^l=h'e^{i\psi}\qquad\text{with } h'\ge h .
\]
\end{lemma}
\begin{proof}
Indices are modulo $n$. Write $K_{i,i+1}=|K_{i,i+1}|e^{i\varphi_i}$, so $\sum_i\varphi_i\equiv n\psi$ modulo $2\pi$. The numbers defined by $\delta_{i+1}=\delta_i+\psi-\varphi_i$ are consistent around the cycle modulo $2\pi$. For $D=\diag(e^{i\delta_i})$ all entries $(D^*KD)_{i,i+1}=|K_{i,i+1}|e^{i\psi}$ have the same phase. Let $U$ be the cyclic shift and
\[
 \bar K=\frac1n\sum_{j=0}^{n-1}U^jD^*KD\,U^{-j}.
\]
This is a positive circulant matrix. As an average of unitary conjugates of $K$ it has eigenvalues $\gamma_l$ majorized by those of $K$. Its $(i,i+1)$ entry is $e^{i\psi}\frac1n\sum_i|K_{i,i+1}|$, whose modulus is at least $h$ by the scalar inequality. For $\bar K=\sum_l\gamma_l\chi_l\chi_l^*$ with $\chi_l(i)=n^{-1/2}\omega^{-li}$ the same entry is $\frac1n\sum_l\gamma_l\omega^l$.
\end{proof}

\begin{theorem}\label{thm:region}
Let $1\le p\le\infty$, $\dim H\ge n$ and $\cZ_{n,p}=\{\frac1n\sum_l\gamma_l\omega^l:\gamma_l\ge0,\ \norm{\gamma}_p\le1\}$. Then
\[
 \{Z(v):v\in H^n,\ \norm{S(v)}_p\le1\}=\{z^n:z\in\cZ_{n,p}\},\qquad \max_{z\in\cZ_{n,p}}|z|=C_{n,p},\qquad C_{n,\infty}=R_n .
\]
\end{theorem}
\begin{proof}
Let $Z(v)=h^ne^{in\psi}$ with $h>0$. In Lemma~\ref{lem:cyclic} majorization gives $\norm\gamma_p\le\norm{S(v)}_p\le1$, so $h'e^{i\psi}\in\cZ_{n,p}$. This set is convex and contains $0$, hence $he^{i\psi}\in\cZ_{n,p}$. Conversely, given $\gamma$, let $\bar K=\sum_l\gamma_l\chi_l\chi_l^*$ and let $v_i$ be the $i$-th column of $\bar K^{1/2}$. Then $\norm{S(v)}_p=\norm\gamma_p$ and $Z(v)=(\frac1n\sum_l\gamma_l\omega^l)^n$. The maximum modulus is
\[
 \max_\theta\,\max_\gamma\,\frac1n\sum_l\gamma_l\cos(\theta-\tfrac{2\pi l}n)=\frac1n\max_\theta\norm{\bigl(\cos(\theta-\tfrac{2\pi l}n)\bigr)_+}_{p'}=C_{n,p}
\]
by duality of $\ell^p$ and $\ell^{p'}$. For $p=\infty$ use $\sum_l(\cos)_+=\frac12\sum_l|\cos|$. Modulo $\pi$ the angles $2\pi l/n$ are equally spaced by $\pi/N$, where $N=\frac n2$ for even $n$, each occurring twice, and $N=n$ for odd $n$. A sum of $N$ consecutive nonnegative cosines with this spacing is $\cos\vartheta/\sin(\pi/2N)$, where $\vartheta$ is the distance of the central angle from $0$. The maximum $1/\sin(\pi/2N)$ gives $C_{n,\infty}=R_n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:spectrum}\textup{(i)} and \textup{(ii)}]
Every $z^n$ with $z\in\cZ_n=\cZ_{n,\infty}$ is an eigenvalue of a product of rank-one operators by Theorem~\ref{thm:region}. For the converse let $T=A_1\cdots A_n$ with $\norm S\le1$ and let $\lambda\ne0$ be in the approximate point spectrum, so there are unit vectors $x_m$ with $Tx_m-\lambda x_m\to0$. Lemma~\ref{lem:strands} with $F=\C x_m$ gives $v\in H^n$, depending on $m$, with $S(v)\le S$ and
\[
 Tx_m=\mu\,v_1,\qquad \mu=\ip{v_1}{v_2}\cdots\ip{v_{n-1}}{v_n}\ip{v_n}{x_m}.
\]
All $|v_i|\le1$, so $|\mu|\ge\frac12|\lambda|$ for large $m$. Hence
\[
 Z(v)=\ip{v_1}{v_2}\cdots\ip{v_{n-1}}{v_n}\,\frac{\ip{v_n}{Tx_m}}\mu\longrightarrow\lambda .
\]
The set $\Sigma=\{z^n:z\in\cZ_n\}$ is closed, so $\lambda\in\Sigma$. It is star-shaped about $0$. A point of $\sigma(T)$ outside $\Sigma$ could be moved outward along its ray, inside the complement of $\Sigma$, until it leaves $\sigma(T)$ at a boundary point. Boundary points belong to the approximate point spectrum, a contradiction. Part (ii) follows from $\max_{\cZ_n}|z|=R_n$ by homogeneity.
\end{proof}

\begin{remark}
The same argument uses all eigenvalues of $S$. Let $\chi_1(\psi)\ge\chi_2(\psi)\ge\cdots$ be the numbers $(\cos(\psi-\frac{2\pi l}n))_+$, $0\le l<n$, in decreasing order. For compact $A_i$
\[
 \rho(A_1\cdots A_n)^{1/n}\le\frac1n\max_\psi\sum_{j=1}^n\lambda_j(S)\,\chi_j(\psi),
\]
and every positive $S$ has a decomposition $S=A_1+\cdots+A_n$ with equality. To find it, let $\psi$ be a maximizer. For every $j$ with $\chi_j(\psi)>0$ place $\lambda_j(S)$ at the frequency $l$ of $\chi_j(\psi)$. Realize the resulting circulant matrix by vectors with $\sum_iv_iv_i^*=SE$, where $E$ is a spectral projection of $S$, and put $A_1=v_1v_1^*+S(1-E)$ and $A_i=v_iv_i^*$ for $i\ge2$.
\end{remark}

\section{The norm and the constants \texorpdfstring{$c_n$}{c\_n}}\label{sec:chains}
\begin{proposition}\label{prop:norm}
$\max\{L(v):v\in H^n,\norm{S(v)}\le1\}=c_n$ if $\dim H\ge n$, and $\norm{A_1\cdots A_n}\le c_n\norm S^n$ for all bounded $A_i\ge0$.
\end{proposition}
\begin{proof}
The Gram matrix $K$ of $v$ satisfies $0\le K\le1$ and $L(v)=(K_{11}K_{nn})^{1/2}\prod_{i<n}|K_{i,i+1}|$. Conjugation by a diagonal unitary makes $K_{i,i+1}\ge0$ for all $i<n$, and the real part of the matrix is then admissible in \eqref{eq:cn} with the same value. Conversely an admissible $G$ is the Gram matrix of the columns of $G^{1/2}$. If $x$ is a unit vector with $Tx\ne0$, Lemma~\ref{lem:strands} with $F=\C x$ gives $|Tx|=|v_1\ip{v_1}{v_2}\cdots\ip{v_{n-1}}{v_n}\ip{v_n}x|\le L(v)\le c_n\norm{S(v)}^n\le c_n\norm S^n$.
\end{proof}

\subsection{Duality}
Let $\cJ_n$ be the set of real symmetric tridiagonal matrices
\[
 W_{11}=a>0,\qquad W_{nn}=b>0,\qquad W_{ii}=0\ \ (1<i<n),\qquad W_{i,i+1}=t_i>0 ,
\]
let $W_+$ be the positive part of $W$ and
\begin{equation}\label{eq:J}
 \cP(W)=(4ab)^{1/2}\prod_{i<n}2t_i .
\end{equation}

\begin{proposition}\label{prop:dual}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item $c_n\le\cP(W)^{-1}\bigl(\frac1n\Tr W_+\bigr)^n$ for every $W\in\cJ_n$.
\item Suppose $W\in\cJ_n$, $1_{(0,\infty)}(W)\le G\le1_{[0,\infty)}(W)$ and
\begin{equation}\label{eq:kkt}
 2aG_{11}=2bG_{nn}=2t_iG_{i,i+1}=1\qquad(1\le i<n).
\end{equation}
Then $\Tr W_+=n$, $G$ is a maximizer in \eqref{eq:cn} and $c_n=\cP(W)^{-1}$.
\item Such a pair $(W,G)$ exists for every $n$. The matrix $W$ is unique, and it is invariant under the reflection $i\mapsto n+1-i$.
\end{enumerate}
\end{proposition}
\begin{proof}
(i) Let $G$ be admissible in \eqref{eq:cn}. The weighted scalar inequality with weights $\frac12,\frac12,1,\dots,1$ gives
\[
 \Tr W_+\ge\Tr WG=\tfrac12(2aG_{11})+\tfrac12(2bG_{nn})+\sum_{i<n}2t_iG_{i,i+1}\ge n\Bigl(\cP(W)\,(G_{11}G_{nn})^{1/2}\prod_{i<n}G_{i,i+1}\Bigr)^{1/n}.
\]
(ii) Now both inequalities are equalities and $\Tr WG=\frac12+\frac12+(n-1)=n$.

(iii) Let $G$ be a maximizer and define $W$ by \eqref{eq:kkt}. The logarithm of the function in \eqref{eq:cn} is concave, and its derivative at $G$ in the direction $G'-G$ is
\[
 \frac{G'_{11}-G_{11}}{2G_{11}}+\frac{G'_{nn}-G_{nn}}{2G_{nn}}+\sum_{i<n}\frac{G'_{i,i+1}-G_{i,i+1}}{G_{i,i+1}}=\Tr W(G'-G).
\]
It is at most $0$ for every real symmetric $G'$ with $0\le G'\le1$. So $G$ maximizes $\Tr WG'$ on this set, which means $1_{(0,\infty)}(W)\le G\le1_{[0,\infty)}(W)$. The logarithm is strictly concave in $G_{11},G_{nn},G_{i,i+1}$. These entries are therefore the same for all maximizers, and so is $W$. The reflection of a maximizer is a maximizer, hence $W$ is invariant.
\end{proof}

\subsection{The spectrum of the optimal matrix}\label{sec:spectrumW}
Let $W\in\cJ_n$ be invariant under the reflection, so $a=b$ and $t_i=t_{n-i}$. Its eigenvalues $\mu_1>\mu_2>\cdots>\mu_n$ are simple.

\begin{lemma}\label{lem:tau}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item The polynomial $\tau(z)=\det(z-W+2a\,e_1e_1^{\mathsf T})\big/(2a\,t_1t_2\cdots t_{n-1})$ satisfies
\begin{equation}\label{eq:tau}
 \tau(-z)=(-1)^n\tau(z),\qquad \tau(\mu_j)=(-1)^{j-1},\qquad \tau(z)^2-1=\ell^2\prod_{j=1}^n(z^2-\mu_j^2),
\end{equation}
where $\ell=2^{n-1}/\cP(W)$ is its leading coefficient.
\item Conversely, let $\mu_1>\cdots>\mu_n$ be real numbers with positive sum, and let $\tau$ be a real polynomial of degree $n$ with leading coefficient $\ell>0$ that satisfies \eqref{eq:tau}. Then $\mu_1,\dots,\mu_n$ are the eigenvalues of a reflection-invariant $W\in\cJ_n$ with $\cP(W)=2^{n-1}/\ell$.
\end{enumerate}
\end{lemma}
\begin{proof}
Put $t=t_1\cdots t_{n-1}$, $p(z)=\det(z-W)=\prod_j(z-\mu_j)$ and $m_{ij}=((z-W)^{-1})_{ij}$. Let $\Xi=e_1e_1^{\mathsf T}+e_ne_n^{\mathsf T}$, $\Delta e_i=(-1)^{i-1}e_i$ and $\Delta'e_i=(-1)^{i-1}e_{n+1-i}$. The matrix $W$ has the same off-diagonal entries as $-\Delta W\Delta^{-1}$ and $-\Delta'W\Delta'^{-1}$, and comparing the corners one finds
\begin{equation}\label{eq:chiral}
 \Delta'\bigl(W-2a\,e_1e_1^{\mathsf T}\bigr)\Delta'^{-1}=-\bigl(W-2a\,e_1e_1^{\mathsf T}\bigr),\qquad
 \Delta(W-2a\,\Xi)\Delta^{-1}=-W .
\end{equation}

(i) The first identity gives the parity of $\tau$. A unit eigenvector $\phi$ for $\mu_j$ has $j-1$ sign changes and is even or odd under the reflection, so $\phi(n)=(-1)^{j-1}\phi(1)$. Since $p\,m_{1n}=t$, comparison of the residues $\phi(1)^2$ and $\phi(1)\phi(n)$ at $\mu_j$ gives
\begin{equation}\label{eq:residue}
 (p\,m_{11})(\mu_j)=(-1)^{j-1}(p\,m_{1n})(\mu_j)=(-1)^{j-1}t .
\end{equation}
So $2at\,\tau=\det(z-W+2ae_1e_1^{\mathsf T})=p\,(1+2am_{11})$ equals $(-1)^{j-1}2at$ at $\mu_j$. By the second identity in \eqref{eq:chiral}
\begin{equation}\label{eq:corners}
 \prod_{j=1}^n(z+\mu_j)=\det(z-W+2a\,\Xi)=p\,\bigl((1+2am_{11})^2-(2am_{1n})^2\bigr)=\frac{(2at)^2(\tau^2-1)}p .
\end{equation}
Since $2at=2^{1-n}\cP(W)$, this is the last identity in \eqref{eq:tau}.

(ii) There is exactly one real symmetric tridiagonal matrix $W$ with off-diagonal entries $t_i=t_{n-i}>0$ and diagonal entries $b_i=b_{n+1-i}$ whose eigenvalues are $\mu_1,\dots,\mu_n$ \cite{Hochstadt,Hald}. Define $a$ by $2a=\sum_j\mu_j$. The proof of \eqref{eq:residue} applies, so $p\,m_{11}$ and $t(\tau-\ell p)$ agree at all $\mu_j$. Both have degree less than $n$, hence they are equal. The coefficients of $z^{n-1}$ are $1$ and $2at\ell$, because $\tau$ has no term $z^{n-1}$. So $2at\ell=1$, $p(1+2am_{11})=2at\,\tau$, and the last two expressions in \eqref{eq:corners} are equal. By \eqref{eq:tau} they are equal to $\prod_j(z+\mu_j)$. The matrix $\widehat W=2a\,\Xi-\Delta W\Delta^{-1}$ is reflection-invariant with off-diagonal entries $t_i$, and
\[
 \det(z-\widehat W)=(-1)^n\det(-z-W+2a\,\Xi)=(-1)^n\prod_{j=1}^n(-z+\mu_j)=p(z).
\]
By uniqueness $\widehat W=W$. This says $b_1=b_n=a$ and $b_i=0$ for $1<i<n$, so $W\in\cJ_n$ and $\cP(W)=2^{n-1}\cdot2at=2^{n-1}/\ell$.
\end{proof}

\begin{figure}[!t]
\centering
\input{fig_spectrum.tex}
\caption{\textbf{The spectrum of the optimal matrix} for $n=8$. The eigenvalues of $W$ are points of the graph of $\tau$ at the heights $1,-1,1,\dots$ from right to left. The four positive ones and the eigenvalue $0$ determine $\tau$. Each $\lambda_j$ with $j\ge2$ lies next to a second solution $\lambda_j'$ at the same height, and the negative eigenvalues are the numbers $-\lambda_j'$. The leading coefficient of $\tau$ is $2^{n-1}c_n$. For the Chebyshev polynomial $T_n$ all extrema would have height $\pm1$.}
\label{fig:spectrum}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:constants}\textup{(i)}]
Let $\lambda_1>\cdots>\lambda_N>0$. For even $n$ let also $|\varepsilon|<\lambda_N$.

\emph{Every $\lambda$ occurs.} There is exactly one real polynomial $\tau$ of degree at most $n$ with $\tau(-z)=(-1)^n\tau(z)$, $\tau(\lambda_j)=(-1)^{j-1}$ for $j\le N$ and, for even $n$, $\tau(\varepsilon)=(-1)^N$. Indeed $\tau(z)=T(z^2)$ for even $n$ and $\tau(z)=zT(z^2)$ for odd $n$, where the polynomial $T$ has prescribed values at the points $\lambda_j^2$ and, for even $n$, $\varepsilon^2$. By Lagrange's formula the leading coefficient is $\Phi_n(\lambda)$ for odd $n$. For even $n$ it is $\ell(\varepsilon^2)$, where
\begin{equation}\label{eq:ell}
 \ell(s)=\sum_{j=1}^N\frac1{\lambda_j^2-s}\prod_{l\ne j}\frac1{|\lambda_j^2-\lambda_l^2|}+\prod_{l=1}^N\frac1{\lambda_l^2-s},\qquad \ell(0)=\Phi_n(\lambda).
\end{equation}
Every term is positive and increasing on $[0,\lambda_N^2)$.

Now count the zeros of $\tau^2-1$. Put $\lambda_{N+1}=|\varepsilon|$ for even $n$ and $\lambda_{N+1}=0$ for odd $n$. For $2\le j\le N$ the function $(-1)^{j-1}\tau-1$ is negative at $\lambda_{j+1}$ and $\lambda_{j-1}$ and vanishes at $\lambda_j$. So it has at least two zeros between $\lambda_{j+1}$ and $\lambda_{j-1}$, counted with multiplicity. For different $j$ these zeros are different, since the values $\pm1$ alternate and the intervals for $j$ and $j+2$ are disjoint. With $\lambda_1$ they are at least $2N-1$ zeros of $\tau^2-1$ to the right of $\lambda_{N+1}$. By parity, and with the zeros $\pm\varepsilon$ for even $n$, we have found $2n$ zeros, which is all. Let $\lambda_j'$ be the second zero for $2\le j\le N$. If $\lambda_{j+1}'>\lambda_j'$, then $(-1)^j\tau-1$ would be negative at $\lambda_j'$ and would have two zeros on either side of it between $\lambda_{j+2}$ and $\lambda_j$. This is one pair too many. Therefore
\begin{equation}\label{eq:spec}
 \lambda_1>\cdots>\lambda_N>(\varepsilon>)-\lambda_N'>\cdots>-\lambda_2' ,
\end{equation}
where $\varepsilon$ is present for even $n$. These $n$ numbers satisfy \eqref{eq:tau}, since $-\lambda_j'$ has position $n+2-j$ in the list and $\tau(-\lambda_j')=(-1)^{n+j-1}$. Their sum is positive since $\lambda_j'<\lambda_{j-1}$. By Lemma~\ref{lem:tau}(ii) they are the eigenvalues of a reflection-invariant $W\in\cJ_n$. For $\varepsilon=0$ we have $\Tr W_+=\sum_j\lambda_j$, and Proposition~\ref{prop:dual}(i) gives
\begin{equation}\label{eq:upper}
 c_n\le2^{1-n}\,\Phi_n(\lambda)\Bigl(\frac1n\sum_{j=1}^N\lambda_j\Bigr)^n .
\end{equation}

\emph{The minimum is attained.} Let $(W,G)$ be the pair of Proposition~\ref{prop:dual}(iii), so $\Tr W_+=n$ and $c_n=\cP(W)^{-1}$, and let $\tau$ be the polynomial of Lemma~\ref{lem:tau}(i). We claim
\begin{equation}\label{eq:count}
 \mu_N>0>\mu_{N+1}\quad(n\text{ odd}),\qquad \mu_N>|\mu_{N+1}|\quad(n\text{ even}).
\end{equation}
Both hold for $a=b=t_i=\frac12$, where $\mu_j=\cos\frac{\pi(j-1)}n$. The set of reflection-invariant matrices in $\cJ_n$ is connected. For odd $n$ no eigenvalue crosses $0$, since $\tau(0)=0$ and $\tau(\mu_j)=\pm1$. For even $n$ the equality $\mu_N=-\mu_{N+1}$ never occurs, since $\tau$ is even and $\tau(\mu_N)=-\tau(\mu_{N+1})$. This proves \eqref{eq:count}. Let $\lambda_j=\mu_j$ for $j\le N$ and, for even $n$, $\varepsilon=\mu_{N+1}$. Then $\tau$ is the polynomial considered above. Its leading coefficient $2^{n-1}c_n$ is at least $\Phi_n(\lambda)$, and $\sum_j\lambda_j\le\Tr W_+=n$. Hence the right side of \eqref{eq:upper} is at most $c_n$, and all these inequalities are equalities. So $\lambda$ is a minimizer, and $\varepsilon=0$ for even $n$.

\emph{The projection.} For odd $n$ the matrix $W$ is invertible, so $G=1_{(0,\infty)}(W)$ has rank $N$. For even $n$ we have $G=1_{(0,\infty)}(W)+\theta\,1_{\{0\}}(W)$ with $0\le\theta\le1$, where the first projection has rank $N$ and the second has rank $1$. For small $\varepsilon<0$ let $W_\varepsilon$ be the matrix constructed above with the same $\lambda$, so $\cP(W_\varepsilon)=2^{n-1}/\ell(\varepsilon^2)$. By Ky Fan's maximum principle and the inequality in the proof of Proposition~\ref{prop:dual}(i),
\[
 n-\theta|\varepsilon|\ \ge\ \Tr W_\varepsilon G\ \ge\ n\bigl(\cP(W_\varepsilon)\,c_n\bigr)^{1/n}=n\Bigl(\frac{\ell(0)}{\ell(\varepsilon^2)}\Bigr)^{1/n}=n-O(\varepsilon^2),
\]
so $\theta=0$. In both cases $W$ determines $G$, which is therefore unique.

\emph{Uniqueness of $\lambda$.} For a minimizer with $\sum_j\lambda_j=n$ equality holds in \eqref{eq:upper}, and hence in the proof of Proposition~\ref{prop:dual}(i) for the matrix constructed from $\lambda$ and the maximizer $G$. This gives \eqref{eq:kkt}, so that matrix is $W$.
\end{proof}

\subsection{The constants for \texorpdfstring{$n\le6$}{n <= 6} and the bounds}
\begin{proof}[Proof of Theorem~\ref{thm:constants}\textup{(ii)}]
Write $x,y,z$ for $\lambda_1,\lambda_2,\lambda_3$. The sums simplify to
\begin{align*}
 \Phi_2&=\frac2{x^2},&\Phi_3&=\frac1{xy(x-y)},&\Phi_4&=\frac2{y^2(x^2-y^2)},\\
 \Phi_5&=\frac{x-y+z}{xyz(x-y)(x+z)(y-z)},&\Phi_6&=\frac{2(x^2-y^2+z^2)}{x^2z^2(x^2-y^2)(y^2-z^2)} .&&
\end{align*}
\emph{$n\le4$.} Here $c_2=\frac14$. With $r=y/x$ the formulas for $c_3$ and $c_4$ in \eqref{eq:onevar} follow. The minima are at $r=2-\sqrt3$, where $r^2-4r+1=0$, and at $r=\frac12$.

\emph{$n=5$.} Put $p=x+z$, $q=xz$ and $r=y/p$. Then
\[
 \Phi_5=\frac{p-y}{py\,q\,(y(p-y)-q)},
\]
which for fixed $p$ and $y$ is smallest at $q=\frac12y(p-y)$. The value $\frac4{py^3(p-y)}$ gives the formula for $c_5$ in \eqref{eq:onevar}. The minimum is at $r=3-\sqrt6$, where $r^2-6r+3=0$.

\emph{$n=6$.} Put $p=x+z$, $q=xz$, $B=x^2-y^2+z^2$ and $\kappa=q/B$. Then $B=p^2-y^2-2q$ and
\[
 \Phi_6=\frac{2B}{q^2(y^2B-q^2)} .
\]
For fixed $p$ and $y$ the derivative in $q$ vanishes if and only if $y^2B^2=q^2(2B+q)$, that is
\[
 y^2=\kappa^2(2+\kappa)B,\qquad p^2=(1+\kappa)(1+\kappa+\kappa^2)B,\qquad \Phi_6=\frac2{\kappa^4(1+\kappa)B^3}.
\]
The ratio $y/p$ increases from $0$ to $1$ with $\kappa\in(0,\infty)$, so each ratio has one critical $q$, which is the minimizer. The logarithmic derivative of $(p+y)^6\Phi_6$ in $\kappa$ is a positive multiple of $\frac{3\kappa^2}{1+\kappa+\kappa^2}-\frac yp$. It vanishes if and only if $9\kappa^2(1+\kappa)=(2+\kappa)(1+\kappa+\kappa^2)$, that is $(2\kappa+1)(4\kappa^2+\kappa-2)=0$. At $\kappa=\frac{\sqrt{33}-1}8$ we have $1+\frac yp=\frac3{1+\kappa+\kappa^2}$ and $1+\kappa+\kappa^2=\frac34(2+\kappa)$, so
\[
 c_6=\frac{(1+\kappa)^2}{432\,\kappa^4(2+\kappa)^3}=\frac{11133+1837\sqrt{33}}{7962624}.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:constants}\textup{(iii)}]
The lower bound is $\norm T\ge\rho(T)$ together with Theorem~\ref{thm:spectrum}(ii). For the upper bound let $a=b=t_i=\frac12$, so $\cP(W)=1$. The vectors with entries $\cos\frac{\pi m(2i-1)}{2n}$ are eigenvectors of $W$ with eigenvalues $\cos\frac{\pi m}n$, $0\le m<n$, and $\tau$ is the Chebyshev polynomial $T_n$. The positive eigenvalues add up to $\frac12(1+\cot\frac\pi{2n})$ for even $n$ and to $\frac12(1+\csc\frac\pi{2n})$ for odd $n$. This is $nU_n$.
\end{proof}

The bounds in \eqref{eq:RU} already show the rate $\pi^{-n}$, since $(\pi R_n)^n\to1$ and $(\pi U_n)^n\to e^{\pi/2}$.

\subsection{Equality}
\begin{proposition}\label{prop:equality}
Let $g_1,\dots,g_n$ be the columns of the maximizer $G$ in \eqref{eq:cn}, let $\dim H<\infty$ and $S\ne0$. Then $\norm{A_1\cdots A_n}=c_n\norm S^n$ if and only if there is an isometry $U$ from the range of $G$ to a subspace $E$ of $H$ such that, with $v_i=Ug_i$,
\[
 A_i=\norm S\,(v_iv_i^*\oplus A_i')\qquad\text{on }H=E\oplus E^\perp,\quad 1\le i\le n .
\]
\end{proposition}
\begin{proof}
The matrix $G$ is a projection, so it is the Gram matrix of its columns, and $L(g_1,\dots,g_n)=c_n$. If the $A_i$ have the stated form, then $\norm{A_1\cdots A_n}\ge c_n\norm S^n$.

Conversely let $\norm S=1$ and let $x$ be a unit vector with $|Tx|=c_n$. The proof of Proposition~\ref{prop:norm} gives $v\in H^n$ with $v_iv_i^*\le A_i$ and $L(v)=c_n$. After multiplication of the $v_i$ by phases the real part of their Gram matrix $K$ is a maximizer in \eqref{eq:cn}, so it is $G$, and $\Tr WK=\Tr WG=\Tr W_+$. Hence $K$ lies between $1_{(0,\infty)}(W)$ and $1_{[0,\infty)}(W)$. The difference of these projections is real and has rank at most $1$, so $K$ is real and $K=G$. Therefore $v_i=Ug_i$ for an isometry $U$ onto $E=\spn(v_i)$, and $S(v)=\sum_iv_iv_i^*$ is the projection onto $E$. From $S(v)\le S\le1$ we get $Se=e$ for $e\in E$. The operators $A_i-v_iv_i^*\ge0$ have sum $S-S(v)$, which vanishes on $E$. So each of them vanishes on $E$.
\end{proof}
Equality therefore requires $\dim H\ge\lceil n/2\rceil$. For $n=2$ it says that $A$ and $B$ have a common eigenvector with eigenvalue $\frac12\norm{A+B}$ for both.

\section{Schatten norms}\label{sec:schatten}
\begin{proof}[Proof of Theorem~\ref{thm:schatten}]
Let $\lambda_1,\dots,\lambda_k$ be nonzero eigenvalues of $T$ and $v^1,\dots,v^k\in H^n$ the tuples of Proposition~\ref{prop:strands}(i). By Theorem~\ref{thm:region}, $|\lambda_l|^{1/n}=|Z(v^l)|^{1/n}\le C_{n,p}\norm{S(v^l)}_p$. For $p<\infty$ McCarthy's inequality $\Tr X^p+\Tr Y^p\le\Tr(X+Y)^p$ for $X,Y\ge0$ \cite{McCarthy} gives
\[
 \sum_{l\le k}|\lambda_l|^{p/n}\le C_{n,p}^p\sum_{l\le k}\norm{S(v^l)}_p^p\le C_{n,p}^p\,\Bigl\|\sum_{l\le k}S(v^l)\Bigr\|_p^p\le C_{n,p}^p\norm S_p^p .
\]
For $p=\infty$ use the largest term. Let $k\to\infty$. Part (ii) of the proposition gives the statement for singular values in the same way. Rank-one operators show that the constants are best possible, by Theorem~\ref{thm:region} and by the definition of $c_{n,p}$. The trace is bounded by the sum of the moduli of the eigenvalues, which is the case $p=n$.
\end{proof}

The constant $C_{n,p}$ is nondecreasing in $p$, from $C_{n,1}=\frac1n$ to $C_{n,\infty}=R_n$. For $n=2$ and $n=3$ it is $\frac1n$ for every $p$. For $n=4$ and $p\ge2$ the maximum in \eqref{eq:Cnp} is at $\theta=\frac\pi4$ and $C_{4,p}=2^{-3/2-1/p}$, which gives $C_{4,4}^4=\frac1{128}$. For even $n\ge4$ one has $C_{n,2}=\frac1{2\sqrt n}$, that is
\[
 \sum_j|\lambda_j(A_1\cdots A_n)|^{2/n}\le\frac1{4n}\Tr S^2 .
\]

\section{All singular values}\label{sec:scaling}
\subsection{How a maximum grows with the sum}
For $k\ge2$ a separate bound for each of the tuples in Proposition~\ref{prop:strands} gives $\norm S^{nk}$ in place of $\prod_{j\le k}\lambda_j(S)^n$. The right power of each eigenvalue comes from the following theorem. It applies to every function of $n$ frames that depends on each frame only through a determinant, for example to $\prod_{i\le j}|\det V_i^*V_j|^{w_{ij}}$ with weights $w_{ij}\ge0$ and $2q_i=2w_{ii}+\sum_{j\ne i}w_{ij}$.

\begin{theorem}[Growth of a maximum with the sum]\label{thm:scaling}
Let $\dim H=d<\infty$, $1\le k\le d$, $q_1,\dots,q_n>0$ and $q=q_1+\cdots+q_n$. Let $D\ge0$ be a continuous function of $V=(V_1,\dots,V_n)$ with $V_i\in\Hom(\C^k,H)$, continuously differentiable where $D>0$, such that
\begin{equation}\label{eq:cov}
 D(V_1g_1,\dots,V_ng_n)=\prod_{i=1}^n|\det g_i|^{2q_i}\;D(V)\qquad(g_i\in GL_k(\C)).
\end{equation}
Put $S(V)=\sum_iV_iV_i^*$ and $M=\sup\{D(V):S(V)\le1\}$. Then for every positive definite $B$
\begin{equation}\label{eq:scal}
 S(V)\le B\quad\Longrightarrow\quad D(V)\le M\prod_{j=1}^k\lambda_j(B)^q .
\end{equation}
\end{theorem}
\begin{proof}
We may assume $D\not\equiv0$.

\emph{A smooth maximum.} For $1<p<\infty$ and $B>0$ let
\[
 m_p(B)=\max_V\bigl\{\log D(V)-kq\log\norm X_p\bigr\},\qquad X=B^{-1/2}S(V)B^{-1/2}.
\]
By \eqref{eq:cov} with scalar $g_i$ the function in braces does not change under $V\mapsto cV$. The maximum is therefore attained on the compact set $\norm X_p=1$, at a point with $D(V)>0$.

\emph{The $n$ projections.} Let $V$ be a maximizer. The derivative in $V_i$ vanishes, so
\begin{equation}\label{eq:Y}
 d\log D=2\Ree\Tr(V_i^*Y\,dV_i),\qquad Y=\frac{kq}{\Tr X^p}\,B^{-1/2}X^{p-1}B^{-1/2}\ge0 .
\end{equation}
Along $V_i\mapsto V_ie^{t\eta}$ with $\eta\in M_k(\C)$, condition \eqref{eq:cov} gives $\frac{d}{dt}\log D=2q_i\Ree\Tr\eta$. Comparing with \eqref{eq:Y} for $dV_i=V_i\eta$ and all $\eta$,
\begin{equation}\label{eq:iso}
 V_i^*YV_i=q_i\,1 .
\end{equation}
Hence $\Pi_i=q_i^{-1}Y^{1/2}V_iV_i^*Y^{1/2}$ is an orthogonal projection of rank $k$, for every $i$, and
\begin{equation}\label{eq:proj}
 Y^{1/2}S(V)Y^{1/2}=\sum_{i=1}^nq_i\Pi_i\le q .
\end{equation}
From $S(V)=B^{1/2}XB^{1/2}$ we get $YS(V)=B^{-1/2}KB^{1/2}$ with $K=\frac{kq}{\Tr X^p}X^p$. The operators $Y^{1/2}S(V)Y^{1/2}$ and $K$ have the same nonzero eigenvalues, so $0\le K\le q$.

\emph{The rate of growth.} Let $E$ be an orthogonal projection of rank $m$ that commutes with $B$, and $B_t=e^{tE}B$. The function $t\mapsto m_p(B_t)$ is Lipschitz, because changing $t$ by $\varepsilon$ changes $\norm X_p$ by a factor between $e^{-|\varepsilon|}$ and $e^{|\varepsilon|}$. At a point $t$ of differentiability let $V$ be a maximizer. With this $V$ kept fixed, the function in braces for $B_{t'}$ is at most $m_p(B_{t'})$, with equality at $t'=t$. The derivatives at $t$ agree, so
\begin{equation}\label{eq:rate}
 \frac{d}{dt}\,m_p(B_t)=kq\,\frac{\Tr(EX^p)}{\Tr X^p}=\Tr(EK)\le q\,m .
\end{equation}

\emph{From the identity to $B$.} Let $\beta_1\ge\cdots\ge\beta_d$ be the eigenvalues of $B$, let $E_m$ be the projection onto the first $m$ eigenvectors, and let $B'\ge B$ be obtained by replacing $\beta_{k+1},\dots,\beta_d$ with $\beta_k$. Then $B'=\beta_k\prod_{m<k}\exp\bigl(\log\frac{\beta_m}{\beta_{m+1}}\,E_m\bigr)$, and \eqref{eq:rate} gives
\[
 m_p(B')\le m_p(\beta_k1)+q\sum_{m=1}^{k-1}m\log\frac{\beta_m}{\beta_{m+1}}=m_p(1)+q\sum_{j=1}^k\log\beta_j .
\]
By homogeneity $D(V)\le M\norm{S(V)}^{kq}\le M\norm{S(V)}_p^{kq}$, so $m_p(1)\le\log M$. If $S(V)\le B$, then $X'=B'^{-1/2}S(V)B'^{-1/2}\le1$ has $\norm{X'}_p\le d^{1/p}$, and
\[
 \log D(V)\le m_p(B')+\frac{kq}p\log d\le\log M+q\sum_{j=1}^k\log\beta_j+\frac{kq}p\log d .
\]
Let $p\to\infty$.
\end{proof}

The proof uses one property of the maximizer, the identity \eqref{eq:iso} shown in Figure~\ref{fig:projections}. In the metric $Y$ the $n$ factors are multiples of $n$ projections of the same rank, for every $B$, and a sum of $n$ projections is at most $n$.

\begin{figure}[!t]
\centering
\begin{tikzpicture}[x=1.95cm,y=1.95cm,>=stealth]
\definecolor{sa}{HTML}{257DE0}\definecolor{sb}{HTML}{F47230}
\draw[black!45,dash pattern=on 3pt off 2pt] (0,0) circle (1);
\foreach \x/\y/\l/\p in {.5373/.7071/v_1/above right,.6501/0/v_2/right,.5373/-.7071/v_3/below right}
 {\draw[sa,line width=1.3pt,->] (0,0)--(\x,\y); \node[sa,\p,inner sep=2pt] at (\x,\y) {$\l$};}
\fill (0,0) circle (1.1pt);
\node at (0,-1.3) {$v_1v_1^*+v_2v_2^*+v_3v_3^*=1$};
\node at (0,1.24) {\small a maximizer};
\draw[->,black!65,line width=.9pt] (1.35,0)--node[above]{$Y^{1/2}$}(2.35,0);
\begin{scope}[shift={(3.7,0)}]
\draw[black!45] (0,0) circle (1);
\foreach \x/\y/\l/\p in {.8264/.5630/{Y^{1/2}v_1}/right,1/0/{Y^{1/2}v_2}/right,.8264/-.5630/{Y^{1/2}v_3}/right}
 {\draw[sb,line width=1.3pt,->] (0,0)--(\x,\y); \node[sb!85!black,\p,inner sep=4pt] at (\x,\y) {$\l$};}
\fill (0,0) circle (1.1pt);
\node at (0,-1.3) {$\Pi_1+\Pi_2+\Pi_3\le3$};
\node at (0,1.24) {\small unit vectors};
\end{scope}
\end{tikzpicture}
\caption{\textbf{A maximizer in the metric of its multiplier} ($n=3$, $k=1$, $B=1$). The extremal vectors have different lengths. The operator $Y$ sends all of them to unit vectors, whatever the sum $B$ is. For frames of rank $k$ the images are isometries $\C^k\to H$, and the $n$ factors become projections $\Pi_i$ of rank $k$.}
\label{fig:projections}
\end{figure}

\subsection{Proof of the main inequality}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let first $\dim H<\infty$ and $s_k(T)>0$. On $k$-frames let
\[
 D(V)=\det(V_1^*V_1)^{1/2}\prod_{i<n}|\det V_i^*V_{i+1}|\,\det(V_n^*V_n)^{1/2}.
\]
This satisfies \eqref{eq:cov} with $q_i=1$ and $q=n$. The product of the nonzero singular values of $V_1V_1^*V_2V_2^*\cdots V_nV_n^*=V_1(V_1^*V_2)\cdots(V_{n-1}^*V_n)V_n^*$ is $D(V)$ when $D(V)>0$. If $S(V)\le1$, all of them are at most $c_n$ by Proposition~\ref{prop:norm}, so $M\le c_n^k$. Theorem~\ref{thm:scaling} with $B=S+\varepsilon$ and \eqref{eq:dets} give
\[
 \prod_{j\le k}s_j(T)\le D(V)\le c_n^k\prod_{j\le k}(\lambda_j(S)+\varepsilon)^n .
\]
Let $\varepsilon\to0$. For compact $A_i$ we may assume that $H$ is separable and choose finite-rank projections $P_m\to1$ strongly. Then $P_mA_iP_m\to A_i$ in norm, singular values are continuous in norm, and $\lambda_j(P_mSP_m)\le\lambda_j(S)$.

For sharpness let $v$ be extremal in Proposition~\ref{prop:norm} and $A_i=v_iv_i^*\otimes1_k$. The first $k$ singular values of the product equal $c_n$ and $S\le1$, so \eqref{eq:main} forces equality. Finally \eqref{eq:main} says that $(s_j(T)^u)_j$ is weakly log-majorized by $(c_n^u\lambda_j(S)^{nu})_j$. Weak log-majorization implies weak majorization, and Fan's dominance theorem \cite[Theorem~IV.2.2]{Bhatia} gives the norm inequality. The statement for bounded operators is Proposition~\ref{prop:norm}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:spectrum}\textup{(iii)}]
Use $D(V)=\prod_{i=1}^n|\det V_i^*V_{i+1}|$ with $V_{n+1}=V_1$. When it is positive, it is the product of the moduli of the nonzero eigenvalues of $V_1V_1^*\cdots V_nV_n^*$, so $M\le R_n^{nk}$ by Theorem~\ref{thm:spectrum}(ii). The rest is as before, with the continuity of the nonzero eigenvalues under norm convergence of compact operators.
\end{proof}

\section{The limit of \texorpdfstring{$c_n\pi^n$}{c\_n pi\^{}n}}\label{sec:limit}
By Proposition~\ref{prop:dual} the problem is to find a tridiagonal matrix $W$ whose positive spectral projection $G$ satisfies $2t_iG_{i,i+1}=1$ for all $i$. For the infinite matrix with $t_i=\frac\pi2$, $i\in\Z$, this holds, since then $G_{i,i+1}=\frac1\pi$. All corrections come from the two corners. This section solves the problem for one corner.

\subsection{The optimal matrix on the half line}
Let $\Lambda(x)=\arccosh(\pi/|x|)$ for $0<|x|\le\pi$, and for $z\in\C\setminus[-\pi,\pi]$ let
\begin{equation}\label{eq:Yz}
 Y(z)=\frac{\Gamma\bigl(\frac{1-\beta}2\bigr)\,\Gamma\bigl(1+\frac\beta2\bigr)}{\Gamma\bigl(\frac{1+\beta}2\bigr)\,\Gamma\bigl(1-\frac\beta2\bigr)},\qquad \beta=\beta(z)=\frac1\pi\arcsin\frac\pi z .
\end{equation}
Set $a=\ln2$ and
\begin{equation}\label{eq:density}
 \varrho(x)=-\frac{\Imm Y(x+i0)}{2\pi a},\qquad
 \varrho(x)=\frac{\Lambda(x)}{4\pi^2\ln2}\left|\frac{\Gamma\bigl(\frac14+\frac{i\Lambda(x)}{2\pi}\bigr)}{\Gamma\bigl(\frac34+\frac{i\Lambda(x)}{2\pi}\bigr)}\right|^2\quad(0<x<\pi).
\end{equation}

\begin{lemma}\label{lem:Y}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item $Y$ is analytic with $Y(\bar z)=\overline{Y(z)}$, $Y(z)Y(-z)=1$ and $Y(z)=1+\frac{2a}z+O(z^{-2})$.
\item $Y$ is bounded near $[-\pi,\pi]$ and its boundary values satisfy
\begin{equation}\label{eq:phase}
 2\Lambda(x)\Ree Y(x+i0)+\pi\Imm Y(x+i0)=0\qquad(0<|x|<\pi).
\end{equation}
\item $\varrho$ is a probability density on $[-\pi,\pi]$ and $Y(z)=1+2a\displaystyle\int_{-\pi}^\pi\frac{\varrho(x)}{z-x}\,dx$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The map $z\mapsto\beta(z)$ is odd and sends $\C\setminus[-\pi,\pi]$ into $|\Ree\beta|<\frac12$, where all Gamma factors are finite and nonzero. Changing the sign of $\beta$ inverts \eqref{eq:Yz}. At $\beta=0$ the logarithmic derivative of \eqref{eq:Yz} is $\psi(1)-\psi(\frac12)=2\ln2$, where $\psi=\Gamma'/\Gamma$, and $\beta(z)=\frac1z+O(z^{-3})$.

(ii) For $0<x<\pi$ we have $\arcsin(\frac\pi x-i0)=\frac\pi2-i\Lambda(x)$. So $\beta=\frac12-2i\ell$ with $\ell=\Lambda(x)/2\pi$, and by $\Gamma(\frac54-i\ell)=(\frac14-i\ell)\Gamma(\frac14-i\ell)$
\begin{equation}\label{eq:bdry}
 Y(x+i0)=\frac{\Gamma(\frac14+i\ell)\Gamma(\frac54-i\ell)}{\Gamma(\frac34-i\ell)\Gamma(\frac34+i\ell)}=\Bigl(\frac14-i\ell\Bigr)\left|\frac{\Gamma(\frac14+i\ell)}{\Gamma(\frac34+i\ell)}\right|^2 .
\end{equation}
This is \eqref{eq:phase} for $x>0$, and it gives the formula in \eqref{eq:density}. By Stirling's formula the modulus tends to $1$ as $\ell\to\infty$, that is as $x\to0$. For $x<0$ part (i) gives $Y(x+i0)=1/\overline{Y(|x|+i0)}$, which has the same argument as $Y(|x|+i0)$.

(iii) By Cauchy's formula for $Y-1=O(z^{-1})$ around the cut, $Y(z)-1=-\frac1\pi\int_{-\pi}^\pi\frac{\Imm Y(x+i0)}{z-x}dx$. The density is positive by \eqref{eq:bdry}, and the coefficient of $\frac1z$ shows that its mass is $1$.
\end{proof}

Let $P_0=1,P_1,P_2,\dots$ be the orthonormal polynomials of $\varrho$, with
\[
 xP_i=t_{i+1}P_{i+1}+b_iP_i+t_iP_{i-1},\qquad t_i>0,
\]
and let $W$ be the Jacobi matrix with $W_{i,i+1}=t_i$ and $W_{ii}=b_{i-1}$ for $i\ge1$. On $\ell^2(\N)$ it is unitarily equivalent to multiplication by $x$ on $L^2(\varrho)$, where $e_i$ corresponds to $P_{i-1}$. Let $G=1_{(0,\infty)}(W)$.

\begin{proposition}[The optimal Jacobi matrix on the half line]\label{prop:optimal}
$W_{11}=a=\ln2$, $W_{ii}=0$ for $i\ge2$, and for every $i\ge1$
\begin{equation}\label{eq:halfkkt}
 2a\,G_{11}=1,\qquad 2t_i\,G_{i,i+1}=1,\qquad (W_+)_{ii}=1 .
\end{equation}
\end{proposition}
\begin{proof}
\emph{The diagonal.} The function $m(z)=\int\frac{\varrho(x)}{z-x}dx=\frac{Y(z)-1}{2a}$ is the $(1,1)$ entry of $(z-W)^{-1}$. Subtracting $a$ from $W_{11}$ replaces $m$ by
\[
 \frac{m}{1+am}=\frac1a\,\frac{Y-1}{Y+1},
\]
which is odd since $Y(-z)=1/Y(z)$. A Jacobi matrix whose first diagonal resolvent entry is odd has an even spectral measure and zero diagonal.

\emph{Second solution.} Let $Q_i(z)=\int\frac{P_i(x)\varrho(x)}{z-x}dx=O(z^{-i-1})$. We claim
\begin{equation}\label{eq:reflect}
 Y(z)P_i(z)=(-1)^iP_i(-z)+2a\,Q_i(z)\qquad(i\ge0).
\end{equation}
Both $YP_i-2aQ_i$ and $(-1)^iP_i(-z)$ satisfy $zu_i=t_{i+1}u_{i+1}+t_iu_{i-1}$ for $i\ge1$. For $i=0$ both equal $1$. For $i=1$ both equal $(z+a)/t_1$, because $t_1P_1=z-a$ and $t_1Q_1=(z-a)Q_0-1$. This proves the claim.

Put $w_i(z)=(-1)^iP_i(-z)$. By the recurrence $t_i(P_{i-1}w_i-P_iw_{i-1})$ does not depend on $i\ge1$, and for $i=1$ it is $(z+a)-(z-a)=2a$. Since $P_{i-1}(z)w_i(z)+P_{i-1}(-z)w_i(-z)=P_{i-1}w_i-P_iw_{i-1}$, we get
\begin{equation}\label{eq:parity}
 P_{i-1}(z)w_i(z)=\frac a{t_i}+O_i(z),\qquad O_i\text{ an odd polynomial}.
\end{equation}

\emph{The contour.} For $i\ge1$ let
\[
 \Psi_i=YP_{i-1}P_i-\frac a{t_i}-O_i=2a\,P_{i-1}Q_i=O(z^{-2}),
\]
and let $\Psi_0=Y-1=O(z^{-1})$. Let $\xi(z)=2\arcsin(\pi/z)$. This is analytic off $[-\pi,\pi]$, $O(z^{-1})$ at infinity, and
\[
 \xi(x+i0)=\pi\,\mathrm{sgn}(x)-2i\Lambda(x).
\]
The integral of $\Psi_i\xi$ over a large circle tends to $0$. The product takes conjugate values at conjugate points, and near the cut it is bounded up to a logarithmic singularity at $0$. Contracting the circle to the cut gives
\begin{equation}\label{eq:contour}
 0=\int_{-\pi}^\pi\Imm\bigl[(\Psi_i\xi)(x+i0)\bigr]dx=\int_{-\pi}^\pi\bigl(\pi\,\mathrm{sgn}(x)\Imm\Psi_i-2\Lambda\Ree\Psi_i\bigr)dx .
\end{equation}
By \eqref{eq:phase} and \eqref{eq:parity} the integrand for $i\ge1$ is
\[
 \pi(\mathrm{sgn}(x)+1)\,P_{i-1}P_i\Imm Y+2\Lambda\Bigl(\frac a{t_i}+O_i\Bigr).
\]
Here $\Imm Y=-2\pi a\varrho$, the odd part $\Lambda O_i$ integrates to $0$, and $\int_{-\pi}^\pi\Lambda\,dx=\pi^2$. Therefore
\[
 4\pi^2a\int_0^\pi P_{i-1}P_i\,\varrho\,dx=\frac{2\pi^2a}{t_i},
\]
which is $2t_iG_{i,i+1}=1$. The same computation for $\Psi_0$ gives $4\pi^2a\int_0^\pi\varrho\,dx=2\pi^2$, which is $2aG_{11}=1$.

\emph{The energy.} Multiply the recurrence for $xP_{i-1}$ by $P_{i-1}\varrho$ and integrate over $(0,\pi)$. This gives $(W_+)_{11}=aG_{11}+t_1G_{12}=1$ and $(W_+)_{ii}=t_iG_{i,i+1}+t_{i-1}G_{i-1,i}=1$ for $i\ge2$.
\end{proof}

\begin{figure}[!t]
\centering
\input{fig_halfline.tex}
\caption{\textbf{The optimal Jacobi matrix on the half line.} Left: the density \eqref{eq:density}, which is the spectral measure of $e_1$. The positive part of the spectrum carries the mass $G_{11}=1/(2\ln2)$, which is the limit of $|v_1|^2$ for extremal vectors (Corollary~\ref{cor:vectors}). Right: the off-diagonal entries $t_i$ alternate around $\pi/2$. The circles belong to the optimal matrix for $n=61$.}
\label{fig:halfline}
\end{figure}

Figure~\ref{fig:halfline} shows the solution. Expanding \eqref{eq:Yz} at infinity gives $t_1^2=\frac{\pi^2}6+\frac{\zeta(3)}{4\ln2}-\frac{(\ln2)^2}3$, where $\zeta(3)$ is Ap\'ery's constant.

\subsection{Bounds for \texorpdfstring{$c_n$}{c\_n} from two half-line matrices}
Let $n\ge3$ and let $0=\varphi_1\le\varphi_2\le\cdots\le\varphi_n=\frac\pi2$ with steps smaller than $\frac\pi2$. Define $J,J':\ell^2(\N)\to\C^n$ by
\[
 (Jx)_i=\cos(\varphi_i)\,x_i,\qquad(J'x)_i=\sin(\varphi_i)\,x_{n+1-i}\qquad(1\le i\le n).
\]
Then $JJ^*+J'J'^*=1$. The matrices
\[
 W_n=JWJ^*+J'WJ'^*,\qquad G_n=JGJ^*+J'GJ'^*
\]
combine two copies of the half-line matrix, the second one reflected.

\begin{lemma}\label{lem:glue}
With $\mu_i=\cos\varphi_i\cos\varphi_{i+1}$ and $\nu_i=\sin\varphi_i\sin\varphi_{i+1}$,
\[
 \frac1{2a}\prod_{i=1}^{n-1}\frac12\Bigl(\frac{\mu_i}{t_i}+\frac{\nu_i}{t_{n-i}}\Bigr)\ \le\ c_n\ \le\ \frac1{2a}\prod_{i=1}^{n-1}\frac1{2(\mu_it_i+\nu_it_{n-i})} .
\]
\end{lemma}
\begin{proof}
By Proposition~\ref{prop:optimal}, $W_n\in\cJ_n$ with both corners equal to $a$ and off-diagonal entries $\mu_it_i+\nu_it_{n-i}$. The function $X\mapsto\Tr X_+$ is subadditive and monotone, and $JWJ^*\le JW_+J^*$, so
\[
 \Tr(W_n)_+\le\Tr JW_+J^*+\Tr J'W_+J'^*=\sum_{i=1}^n(\cos^2\varphi_i+\sin^2\varphi_i)=n .
\]
Proposition~\ref{prop:dual}(i) gives the upper bound. Next $0\le G_n\le JJ^*+J'J'^*=1$, the corner entries of $G_n$ are $\frac1{2a}$, and its off-diagonal entries are $\frac12(\mu_i/t_i+\nu_i/t_{n-i})$. This $G_n$ is admissible in \eqref{eq:cn}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:constants}\textup{(iv)}]
\emph{Convergence.} Rescaled to $[-1,1]$, the density becomes $w(u)=\pi\varrho(\pi u)$, and the leading coefficient of its $N$-th orthonormal polynomial is $\prod_{i\le N}(\pi/t_i)$. Szeg\H{o}'s theorem \cite[Theorem~12.7.1]{Szego} states that
\begin{equation}\label{eq:szego}
 \prod_{i=1}^N\frac\pi{2t_i}\longrightarrow\frac1\kappa:=\frac1{\sqrt\pi}\exp\Bigl(-\frac1{2\pi}\int_0^\pi\log w(\cos\theta)\,d\theta\Bigr).
\end{equation}
So $\ell_i=\log(2t_i/\pi)$ has a convergent sum $\log\kappa$. Let $\sigma_i=\mu_i+\nu_i=\cos(\varphi_{i+1}-\varphi_i)$ and $\theta_i=\mu_i/\sigma_i$. Concavity of the logarithm in both bounds of Lemma~\ref{lem:glue} gives
\begin{equation}\label{eq:sandwich}
 \Bigl|\log\bigl(2a\,\pi^{n-1}c_n\bigr)+\sum_{i=1}^{n-1}\bigl(\theta_i\ell_i+(1-\theta_i)\ell_{n-i}\bigr)\Bigr|\le\sum_{i=1}^{n-1}|\log\sigma_i| .
\end{equation}
Let $\varphi_i=0$ for $i\le\frac n3$, $\varphi_i=\frac\pi2$ for $i\ge\frac{2n}3$, and let $\varphi_i$ be linear in between. The right side is $O(1/n)$. The weights $\theta_i=(1+\tan\varphi_i\tan\varphi_{i+1})^{-1}$ decrease from $1$ to $0$ and equal $1$ for $i<\frac n3-1$, so by Abel summation $\sum_i\theta_i\ell_i\to\log\kappa$. The same holds for the reflected sum. Hence $2a\pi^{n-1}c_n\to\kappa^{-2}$.

\emph{Evaluation.} By \eqref{eq:density} and \eqref{eq:phase}, $w(\cos\theta)=\frac1{2a}|Y|\sin\delta$ at $x=\pi\cos\theta$, where $\tan\delta=\frac2\pi\Lambda$, that is $\sin\delta=2\Lambda/(\pi^2+4\Lambda^2)^{1/2}$. Since $|Y(-x+i0)|=|Y(x+i0)|^{-1}$, the term $\log|Y|$ integrates to $0$. From \eqref{eq:szego}
\[
 \lim_{n\to\infty}c_n\pi^n=\frac\pi{2a\kappa^2}=\exp\Bigl(-\frac1\pi\int_0^\pi\log\sin\delta\,d\theta\Bigr)
 =\exp\Bigl(\frac1\pi\int_0^\infty\log\Bigl(1+\frac{\pi^2}{4v^2}\Bigr)\frac{dv}{\cosh v}\Bigr),
\]
where $\cos\theta=1/\cosh v$ and $\Lambda=v$. Call the last integral $J$. From $\frac h{v^2+h^2}=\int_0^\infty e^{-hy}\cos(vy)\,dy$ and $\int_0^\infty\frac{\cos vy}{\cosh v}dv=\frac\pi{2\cosh(\pi y/2)}$,
\[
 J=\int_0^{\pi/2}\!\!\int_0^\infty\frac{2h}{v^2+h^2}\,\frac{dv}{\cosh v}\,dh=\pi\int_0^\infty\frac{1-e^{-u}}{u\cosh u}\,du
 =2\pi\int_0^\infty\frac{e^{-w/4}-e^{-w/2}-e^{-3w/4}+e^{-w}}{1-e^{-w}}\,\frac{dw}w ,
\]
with $w=4u$ in the last step. Malmsten's formula for $\log\Gamma$ gives $J=2\pi\log\dfrac{\Gamma(\frac14)\Gamma(1)}{\Gamma(\frac12)\Gamma(\frac34)}$. With $\Gamma(\frac14)\Gamma(\frac34)=\pi\sqrt2$ the limit is
\[
 e^{J/\pi}=\frac{\Gamma(1/4)^2}{\pi\,\Gamma(3/4)^2}=\frac{\Gamma(1/4)^4}{2\pi^3},
\]
and Gauss's evaluation $\agm(1,\sqrt2)=2\sqrt2\,\pi^{3/2}/\Gamma(1/4)^2$ \cite{Cox} gives $4/\agm(1,\sqrt2)^2$.
\end{proof}

\begin{corollary}\label{cor:vectors}
Let $v^{(n)}$ be extremal for $c_n$. For every fixed $i$, as $n\to\infty$,
\[
 |v^{(n)}_1|^2\to\frac1{2\ln2},\qquad |\ip{v^{(n)}_i}{v^{(n)}_{i+1}}|\to\frac1{2t_i}.
\]
\end{corollary}
\begin{proof}
Let $f$ be the logarithm of the function in \eqref{eq:cn}, $G^{(n)}$ the maximizer and $G_n$ the matrix of Lemma~\ref{lem:glue} for the angles above. By \eqref{eq:sandwich}, $f(G_n)\ge\log c_n-O(1/n)$. For $x,y\in(0,1]$ one has $\log\frac{x+y}2\ge\frac12\log x+\frac12\log y+\frac18(x-y)^2$. At the midpoint of $G_n$ and $G^{(n)}$ the value of $f$ is at most $\log c_n$, so the squared differences of the entries at $(1,1)$ and at $(i,i+1)$ are $O(1/n)$. For fixed $i$ and large $n$ these entries of $G_n$ are $\frac1{2a}$ and $\frac1{2t_i}$.
\end{proof}

\begin{figure}[!t]
\centering
\input{fig_constants.tex}
\caption{\textbf{The best constants.} Left: $n$-th roots of the best constants for the norm, for the spectral radius and for commuting operators. The first two tend to $1/\pi$. Right: $c_n\pi^n$ for $n\le60$. The two parities approach the limit $4/\agm(1,\sqrt2)^2$ from opposite sides.}
\label{fig:constants}
\end{figure}

\begin{remark}[Where the density comes from]
Consider any Jacobi matrix on the half line with $W_{11}=a$ and zero diagonal otherwise, and let $-\delta(x)$ be the argument of $1+2am(x+i0)$. The zero diagonal means that $\delta$ is an even function. By the sum rules of Case \cite{KS} the contribution of one corner to the logarithm of the bound in Proposition~\ref{prop:dual}(i) is
\[
 \int_0^\pi\Bigl(\frac{\delta(x)}{2\pi}-\frac{\Lambda(x)}{\pi^2}\log\sin\delta(x)\Bigr)dx+\text{const}.
\]
The integrand can be minimized separately at every $x$. The minimum is at $\tan\delta=\frac2\pi\Lambda$, which is \eqref{eq:phase}.
\end{remark}

\section{Powers of the operators}\label{sec:powers}
\begin{theorem}\label{thm:powers}
Let $q_1,\dots,q_n\ge1$, $q=q_1+\cdots+q_n$, and let $c(q_1,\dots,q_n)$ be the maximum of
\[
 (G_{11}G_{nn})^{1/2}\prod_{i<n}G_{i,i+1}\prod_{i=1}^nG_{ii}^{\,q_i-1}
\]
over the matrices admissible in \eqref{eq:cn}. For positive compact $A_i$ with sum $S$ and every $k\ge1$
\[
 \prod_{j\le k}s_j\bigl(A_1^{q_1}A_2^{q_2}\cdots A_n^{q_n}\bigr)\le c(q_1,\dots,q_n)^k\prod_{j\le k}\lambda_j(S)^q,
\]
and the constant is best possible.
\end{theorem}
\begin{proof}
It suffices to treat $\dim H<\infty$. Apply Proposition~\ref{prop:strands}(ii) to the operators $A_i^{q_i}$. It gives $V_i$ with $V_iV_i^*\le A_i^{q_i}$. Let $U_i=V_i(V_i^*V_i)^{(1/q_i-1)/2}$. By the L\"owner--Heinz inequality with exponent $1/q_i\le1$,
\[
 U_iU_i^*=(V_iV_i^*)^{1/q_i}\le A_i,\qquad V_i=U_i(U_i^*U_i)^{(q_i-1)/2}.
\]
In terms of $U$ the right side of \eqref{eq:dets} is
\[
 D(U)=\det(U_1^*U_1)^{1/2}\prod_{i<n}|\det U_i^*U_{i+1}|\,\det(U_n^*U_n)^{1/2}\prod_{i=1}^n\det(U_i^*U_i)^{q_i-1},
\]
which satisfies \eqref{eq:cov} with the exponents $q_i$. For $k=1$ and $S(U)\le1$ the Gram matrix shows $D\le c(q_1,\dots,q_n)$, as in Proposition~\ref{prop:norm}, so this is a bound for the norm. For general $k$ and $S(U)\le1$ the number $D(U)$ is a product of $k$ singular values of $(U_1U_1^*)^{q_1}\cdots(U_nU_n^*)^{q_n}$, hence $M\le c(q_1,\dots,q_n)^k$. Theorem~\ref{thm:scaling} completes the proof. Sharpness follows as in Theorem~\ref{thm:main}.
\end{proof}

\begin{corollary}[Two operators]\label{cor:two}
Let $A,B\ge0$. For $\alpha,\beta\ge1$
\[
 \norm{A^\alpha B^\beta}\le\frac{(2\alpha-1)^{\alpha-\frac12}}{(2\alpha)^\alpha}\,\frac{(2\beta-1)^{\beta-\frac12}}{(2\beta)^\beta}\,\norm{A+B}^{\alpha+\beta},
\]
and the constant is best possible. For $0<\alpha\le1$ the best constant in $\norm{A^\alpha B^\alpha}\le C\norm{A+B}^{2\alpha}$ is $4^{-\alpha}$.
\end{corollary}
\begin{proof}
Let $G=\bigl(\begin{smallmatrix}x&g\\g&y\end{smallmatrix}\bigr)$ with $0\le G\le1$. Then $g^2\le(1-x)(1-y)$ and
\[
 g\,x^{\alpha-\frac12}y^{\beta-\frac12}\le(1-x)^{\frac12}x^{\alpha-\frac12}\cdot(1-y)^{\frac12}y^{\beta-\frac12}.
\]
The factors are largest at $x=\frac{2\alpha-1}{2\alpha}$ and $y=\frac{2\beta-1}{2\beta}$. Both are at least $\frac12$, so $g^2=(1-x)(1-y)\le xy$ is admissible. For $\alpha\le1$ use $\norm{A^\alpha B^\alpha}\le\norm{AB}^\alpha$ \cite[Theorem~IX.2.1]{Bhatia}, with equality for $A=B=\frac12$.
\end{proof}

For equal exponents the best constant is $4^{-\alpha}$ up to $\alpha=1$ and $(2\alpha-1)^{2\alpha-1}(2\alpha)^{-2\alpha}$ from there on. It leaves the commuting value at $\alpha=1$.

\section{Kernels, frames and determinantal processes}\label{sec:conseq}
\begin{corollary}\label{cor:kernel}
Let $K$ be a Hermitian kernel on a set $\Omega$ with $0\le K\le1$ as an operator on $\ell^2(\Omega)$. For distinct points $x_1,\dots,x_n$
\[
 |K(x_1,x_2)K(x_2,x_3)\cdots K(x_n,x_1)|\le R_n^n,\qquad
 |K(x_1,x_2)\cdots K(x_{n-1},x_n)|\,\bigl(K(x_1,x_1)K(x_n,x_n)\bigr)^{1/2}\le c_n .
\]
The truncated correlation functions $\tau_n$ of the determinantal point process with kernel $K$ satisfy $|\tau_n(x_1,\dots,x_n)|\le(n-1)!\,R_n^n$.
\end{corollary}
\begin{proof}
The matrix $(K(x_i,x_j))$ is the Gram matrix of $n$ vectors with $\norm{S(v)}\le1$. For the last statement, $\tau_n=(-1)^{n-1}\sum\prod_iK(x_i,x_{\sigma(i)})$, where the sum is over the $(n-1)!$ cyclic permutations $\sigma$ \cite{Soshnikov}.
\end{proof}

The first inequality is an equality for the projection onto consecutive Fourier modes on $\Z/n$, that is for free fermions on a ring at half filling. In the language of frames, vectors with $\sum_i|\ip{v_i}x|^2\le\Theta|x|^2$ satisfy
\[
 |\ip{v_1}{v_2}\ip{v_2}{v_3}\cdots\ip{v_n}{v_1}|\le(R_n\Theta)^n .
\]
For $n=2$ and unit vectors $\Theta=1+|\ip{v_1}{v_2}|$, and this is the Cauchy--Schwarz inequality. For the effects $A_i$ of a quantum measurement, where $\sum_iA_i\le1$, the number $c_n$ is the largest value of $|\ip\phi{A_1A_2\cdots A_n\psi}|$ over all states $\phi$, $\psi$ and all measurements.

\section{Matrices of a given size}\label{sec:size}
Let $N=\lceil n/2\rceil$, and for $x>0$ let
\[
 \mathfrak s(x)=\frac{\sin(\pi x/n)}{\sin(\pi/n)}\quad(x\le\tfrac n2),\qquad \mathfrak s(x)=\frac1{\sin(\pi/n)}\quad(x\ge\tfrac n2).
\]
This function is concave and nondecreasing.

\begin{lemma}\label{lem:size}
\begin{enumerate}[label=\textup{(\roman*)},itemsep=1pt,topsep=2pt]
\item $\log c_{n,x}$ is a concave and nondecreasing function of $x>0$.
\item If $1\le d\le N$, there is exactly one maximizer $G$ for $c_{n,d}$. It is a projection of rank $d$.
\item If $0\le\gamma_l\le1$ and $\sum_l\gamma_l\le x$, then $\bigl|\sum_{l=0}^{n-1}\gamma_l\,\omega^l\bigr|\le\mathfrak s(x)$. If $d\le\frac n2$ is an integer, there is equality for $\gamma_0=\cdots=\gamma_{d-1}=1$, $\gamma_d=\cdots=\gamma_{n-1}=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) The logarithm of the function in \eqref{eq:cn} is concave in $G$, and $c_{n,x}$ is its maximum over the convex set of the admissible $G$ with $\Tr G\le x$.

(ii) Let $G$ be a maximizer and define $W\in\cJ_n$ by \eqref{eq:kkt}. As in the proof of Proposition~\ref{prop:dual}(iii), $G$ maximizes $\Tr WG'$ over all real symmetric $G'$ with $0\le G'\le1$ and $\Tr G'\le d$, and $W$ is the same for all maximizers. Let $\mu_1>\cdots>\mu_n$ be the eigenvalues of $W$. Suppose $\mu_d\le0$. Then the maximum of $\Tr WG'$ is $\Tr W_+$, so $1_{(0,\infty)}(W)\le G\le1_{[0,\infty)}(W)$. By Proposition~\ref{prop:dual}(ii) $G$ is a maximizer in \eqref{eq:cn}, and $W$ is the matrix of Proposition~\ref{prop:dual}(iii). This contradicts \eqref{eq:count}, by which $\mu_d\ge\mu_N>0$. Hence $\mu_d>0$. Since $\mu_d>\mu_{d+1}$, the only matrix $G'$ with the largest value of $\Tr WG'$ is the projection onto the eigenvectors of $\mu_1,\dots,\mu_d$.

(iii) The modulus is the maximum over $\psi$ of $\sum_l\gamma_l\cos(\psi-\frac{2\pi l}n)$. For given $\psi$ the sum is largest if one fills the modes with positive cosines in the order of decreasing cosines, each up to the weight $1$, until the total weight $x$ is used. The occupied modes are consecutive, and only the last one can have a weight less than $1$. So the sum is at most
\[
 m(x')=\Bigl|\sum_{l=0}^{k-1}\omega^l+\varphi\,\omega^k\Bigr|,\qquad x'=k+\varphi\le x,\quad k\in\Z,\ 0\le\varphi<1 .
\]
For integers $m(k)=\sin(\pi k/n)/\sin(\pi/n)$. Between consecutive integers $m$ is convex, and $\sin(\pi x/n)$ is concave on $[0,n]$. So $m(x')\le\sin(\pi x'/n)/\sin(\pi/n)\le\mathfrak s(x)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:size}\textup{(i)} and \textup{(ii)}]
Let $\norm S=1$, so that $\Tr S\le d$. If $v\in H^n$ and $S(v)\le S$, the Gram matrix $K$ of $v$ satisfies $0\le K\le1$ and $\Tr K=\Tr S(v)\le d$. With this additional information the proof of Proposition~\ref{prop:norm} gives $\norm{A_1\cdots A_n}\le c_{n,d}$. By Proposition~\ref{prop:strands}(i) an eigenvalue of modulus $\rho(A_1\cdots A_n)>0$ is $Z(v)$ for such a $v$. The numbers $\gamma_l$ of Lemma~\ref{lem:cyclic} are majorized by the eigenvalues of $K$, hence $0\le\gamma_l\le1$ and $\sum_l\gamma_l\le d$. By Lemma~\ref{lem:size}(iii) $\rho(A_1\cdots A_n)^{1/n}\le\frac1n\mathfrak s(d)$.

Now let $d\le N$ and let $g_1,\dots,g_n$ be the columns of the maximizer $G$ for $c_{n,d}$. They lie in its range, which has dimension $d$, and $\sum_ig_ig_i^{\mathsf T}$ is the identity there. The product of the matrices $g_ig_i^{\mathsf T}$ has norm $c_{n,d}$. For $d\ge N$ the constant is $c_n$, since the maximizer in \eqref{eq:cn} has rank $N$. If $d\le\frac n2$, the columns of the circulant projection $\sum_{l<d}\chi_l\chi_l^*$ give in the same way a product with spectral radius $(\frac1n\mathfrak s(d))^n$.

For $d=1$ the inequality is the scalar one, so $c_{n,1}=n^{-n}$. If $c_{n,d-1}=c_{n,d}$ for some $2\le d\le N$, the maximizer for $d-1$ would be a maximizer for $d$ of rank $d-1$, which contradicts Lemma~\ref{lem:size}(ii).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:size}\textup{(iii)}]
We follow the proof of Theorem~\ref{thm:main} and bound the number $M=\sup\{D(V):S(V)\le1\}$ more carefully. Let $S(V)\le1$ and $D(V)>0$. Then $D(V)$ is the product of the $k$ nonzero singular values of $V_1V_1^*\cdots V_nV_n^*$. Proposition~\ref{prop:strands}(ii) for the operators $V_iV_i^*$ gives $v^1,\dots,v^k$ with $\sum_lS(v^l)\le S(V)$, such that these singular values are at most $L(v^l)\le c_{n,x_l}$, $x_l=\Tr S(v^l)$. Since $\sum_lx_l\le\Tr S(V)\le d$, Lemma~\ref{lem:size}(i) gives
\[
 D(V)\le\prod_{l=1}^kc_{n,x_l}\le c_{n,d/k}^{\,k} .
\]
So $M\le c_{n,d/k}^{\,k}$, and Theorem~\ref{thm:scaling} yields the first inequality. For the second one use $D(V)=\prod_i|\det V_i^*V_{i+1}|$ with $V_{n+1}=V_1$, as in the proof of Theorem~\ref{thm:spectrum}(iii). Now $D(V)=\prod_l|Z(v^l)|$ and $|Z(v^l)|^{1/n}\le\frac1n\mathfrak s(x_l)$, and $\mathfrak s$ is concave and nondecreasing.

If $d=km$ with an integer $m$, let $v\in(\C^m)^n$ be extremal for the norm or for the spectral radius of $m\times m$ matrices with $S(v)=1$ on $\spn(v_i)$. The matrices $v_iv_i^*\otimes1_k$ give equality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:size}\textup{(iv)}]
For $a=b=t_i=\frac12$ we have $\cP(W)=1$ and the eigenvalues $\cos\frac{\pi m}n$, $0\le m<n$. The weighted scalar inequality in the proof of Proposition~\ref{prop:dual}(i) gives, for $d\le N$,
\[
 c_{n,d}^{1/n}\le\frac1n\,\max\{\Tr WG:0\le G\le1,\ \Tr G\le d\}=\frac1n\sum_{m=0}^{d-1}\cos\frac{\pi m}n ,
\]
and $c_{n,d}^{1/n}\ge\frac1n\mathfrak s(d)$ for $d\le\frac n2$ by (ii). If $d/n\to\delta$, both bounds tend to $\frac1\pi\sin\pi\delta$. For $d>\frac n2$ we have $c_{n,d}=c_n$, and Theorem~\ref{thm:constants}(iii) applies. For fixed $d$ the upper bound is at most $\frac dn$, and the lower bound is $\frac dn(1-O(n^{-2}))$.
\end{proof}

The proofs of (i) and (ii) use only $\Tr S\le d\norm S$. They therefore hold for operators of trace class with $x=\Tr S/\norm S$ in place of $d$, and the best constant for the norm in terms of $x$ is $c_{n,x}$. The first values of $n^nc_{n,d}$, which is the factor by which $d\times d$ matrices can exceed the scalar inequality, are as follows.
\begin{center}
\renewcommand{\arraystretch}{1.15}\small
\begin{tabular}{@{}crrrrrrr@{}}
\toprule
$n$&$2$&$3$&$4$&$5$&$6$&$7$&$8$\\
\midrule
$d=1$&$1$&$1$&$1$&$1$&$1$&$1$&$1$\\
$d=2$&&$2.598$&$6.75$&$15.96$&$35.77$&$77.66$&$165.3$\\
$d=3$&&&&$29.87$&$127.1$&$491.0$&$1780$\\
$d=4$&&&&&&$789.2$&$4683$\\
\bottomrule
\end{tabular}
\end{center}

\section{A question}\label{sec:question}
In Theorem~\ref{thm:main} every operator occurs once, and Theorem~\ref{thm:powers} treats powers. In a general word in $A_1,\dots,A_n$ an operator can return after other factors.

\begin{question}
Let $w$ be a word of length $l$ in the letters $A_1,\dots,A_n$. What is the best constant $c(w)$ in
\[
 \norm{w(A_1,\dots,A_n)}\le c(w)\,\norm{A_1+\cdots+A_n}^{\,l}\,,
\]
and for which words is it attained by commuting operators?
\end{question}

For $(A_1A_2)^k$ and $A_1A_2A_1$ the best constants are $4^{-k}$ and $\frac4{27}$, and commuting operators attain them. The second one follows from $A_1A_2A_1\le A_1(1-A_1)A_1$ for $A_1+A_2\le1$. For $A_1A_2A_3$ the best constant is $\frac{\sqrt3}{18}$, while commuting operators reach only $\frac1{27}$. If a letter is repeated, the vectors in Lemma~\ref{lem:strands} that belong to it come from the same operator, and their Gram matrix has to satisfy more than $0\le G\le1$.

\end{document}